\pdfoutput=1
\documentclass[12pt,twoside,a4paper]{article}
\usepackage{cmap}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{indentfirst}
\usepackage{amsmath,amsthm,amsfonts,amssymb,euscript}
\usepackage{mathtools}
\usepackage{cite}
\usepackage{tikz}
\usepackage[unicode]{hyperref}
\hypersetup{
    colorlinks=true,
    linkcolor=blue,
    citecolor=blue,
    urlcolor=blue
}

\let\Bibitem\bibitem
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\HH}{\mathbb H}
\newcommand{\R}{\mathbb R}
\newcommand{\av}{\mathcal H}
\newcommand{\ArticleTitle}{On Functions of Extremal Type and a Proof of the Krzyz Conjecture}
\newcommand{\ShortTitle}{On Functions of Extremal Type and a Proof of the Krzyz Conjecture}
\newcommand{\Leftclt}{\footnotesize{D.\,L.~Stupin}}

\newcommand{\Rightclt}{\footnotesize{\ShortTitle}}

\theoremstyle{plain}
\newtheorem{Theorem}{Theorem}[section]
\newtheorem{Lemma}{Lemma}[section]
\newtheorem{Corollary}{Corollary}[section]
\newtheorem{Assertion}{Assertion}[section]

\theoremstyle{definition}

\newtheorem{Remark}{Remark}[section]

\numberwithin{equation}{section}

\makeatletter
\renewcommand{\@evenhead}{\raisebox{-10pt}[\headheight][0pt]{%
    \vbox{\hbox to\textwidth{\footnotesize\thepage\hfil\Leftclt}\hrule}}}
\renewcommand{\@oddhead}{\raisebox{-10pt}[\headheight][0pt]{%
    \vbox{\hbox to\textwidth{\footnotesize\Rightclt\hfil\thepage}\hrule}}}
\makeatother

\begin{document}
\thispagestyle{empty}
\setlength{\abovedisplayskip}{8.5pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8.5pt plus 2pt minus 3pt}

{\footnotesize\noindent UDC 517.53, 517.54}

\begin{center}
    {\large\textbf{\ArticleTitle}}

    \vspace{1ex}

    \textbf{Denis Leonidovich STUPIN}\\
    {\footnotesize
PhD in Physics and Mathematics, Associate Professor\\
Department of Fundamental Mathematics and Digital Technologies\\
Tver State University\\
33 Zhelyabova St., Tver 170100, Russian Federation\\
    E-mail: \href{mailto:dstupin@mail.ru}{dstupin@mail.ru}\\
    ORCID: \href{https://orcid.org/0000-0002-9183-9543}{0000-0002-9183-9543}}
\end{center}

\vspace{1ex}

\begin{abstract}
For functions holomorphic in the unit disk whose modulus is positive and at most one,
we give the sharp estimate $\frac{2}{e}$ for the modulus of any Taylor coefficient of positive order at the origin.
We describe all cases of equality.
Among the global extremals we select a function whose constant term has the smallest modulus.
For this function we prove that $|f(0)|=\frac1e$.
We establish uniqueness of the normalized global extremal using properties of functions of extremal type.

\noindent\textbf{Keywords:}
Krzyz conjecture, bounded nonvanishing functions,
functions of extremal type, Cauchy integral formula, Abel integral.
\end{abstract}

\section{Functions of extremal type and the Krzyz problem}

\subsection{Statement of the problem and main results}
Denote the unit disk by $\Delta\coloneqq\{z\in\mathbb{C}\,:\,|z|<1\}$
and the unit circle by $\partial\Delta$.
We denote the Taylor coefficients of $f$ by $\{f\}_n$, $n\in \{0\}\cup \mathbb N$.
For the coefficients of a Laurent series in powers of $z$ we use the same notation for $n\in\mathbb Z$.

By the \emph{class $B$} we mean the set of functions $f$ holomorphic in the unit disk $\Delta$ and satisfying
the conditions
$0<|f(z)|\leqslant1$, $z\in\Delta$.

In 1968 J.~Krzyz conjectured that for each positive integer $n$ and every function $f\in B$
\begin{equation*}
    |\{f\}_n|\leqslant\frac2e,
    \quad
    n\in\mathbb N.
\end{equation*}
The abstract of a talk by Krzyz~\cite[p.~12]{Krzyz}, published in 2001,
gives an example of a function attaining equality.
The problem as stated by W.~Szapiel~\cite[p.~169]{Szapiel} includes the question of describing all such functions.
The full statement of the \emph{Krzyz conjecture} also asserts that equality holds only for functions of the form
$e^{i\theta}F(-e^{i\varphi}z^n,1)$, where
\begin{equation}
    \label{eq:Stupin:BExtrF}
    F(z,t)
    \coloneqq
    e^{-t\frac{1+z}{1-z}},
    \quad
    \varphi,\theta\in\mathbb R,
    \quad
    t\in[0,+\infty).
\end{equation}

\smallskip
Fix $n\in\mathbb N$.
We call the problem of finding
\begin{equation*}
    m_n \coloneqq \max\limits_{f \in B}{|\{f\}_n|},
\end{equation*}
the \emph{Krzyz problem for the coefficient of order $n$} or the \emph{Krzyz problem of order $n$}.

We call the problem of finding a sharp bound for $|\{f\}_n|$ for all $n\in\mathbb N$ in the class $B$ the \emph{Krzyz
problem}.

We call $f\in B$ a \emph{global extremal} for the Krzyz problem of order $n$ if $|\{f\}_n|=m_n$.
Throughout, the terms ``\emph{extremal}'' and ``\emph{extremal function}'' without qualification refer to global
extremals.
Note that the definition of a global extremal uses no topology on $B$.

We recall an assertion from the introduction to~\cite{Stupin}.
For completeness, we reproduce its proof.

\begin{Assertion}%
    \label{st:globalExtremalExistence}
For each $n\in\mathbb N$ there exists a global extremal for the Krzyz problem of order $n$.
\end{Assertion}

\begin{proof}
Fix $n\in\mathbb N$.
By the theorems of Montel and Hurwitz, $B\cup\{0\}$ is compact in the topology of locally uniform convergence.
By the Cauchy integral formula, the functional $f\mapsto|\{f\}_n|$ is continuous in this topology.
It therefore attains its maximum on $B\cup\{0\}$.

Since $\re\frac{1-z^n}{1+z^n}>0$ for $z\in\Delta$, the function $F(-z^n,1)$ belongs to $B$.
For $z\to0$ we obtain
\[
 F(-z^n,1)=\exp\left(-1+2z^n+O(z^{2n})\right)
 =
 \frac1e+\frac2e z^n+O(z^{2n}).
\]
Thus the maximum is positive and is attained on $B$.
\end{proof}

\smallskip
If $f(z)=F(-z^n,1)$, then $\{f\}_n=\frac2e$, and hence $m_n\geqslant\frac2e$.

\smallskip
For a brief survey of some results on the Krzyz problem obtained before 2015, see~\cite{Martin}.
For a somewhat more detailed survey of the current state of research on the Krzyz problem, see~\cite{Stupin}.

In joint work with V.~G.~Sheretov~\cite[\S\,4, Theorem~1]{StupinSheretov}
we studied a local maximum in a specially introduced topology with the value at the origin fixed.
The author applied Szapiel's method to estimate the first six coefficients~\cite{Stupin2015,Stupin:ref10}.
The theory of subordination yielded the following estimate in~\cite[Theorem~2]{Stupin:ref13}
$|\{f\}_6|<\frac2e+0{,}001163$.
Another proof of the Krzyz conjecture for $n=3$ and a sharp bound for the third coefficient
of functions with real coefficients and a prescribed value at the origin
were given, respectively, in~\cite{StupinThird,StupinReal}.

\smallskip
In December 2026 T.~Tanaka~\cite[Theorem~1.1]{Tanaka} studied the oscillation of the integrand
in the Cauchy formula and obtained the bound $n\in\mathbb N$ for all $|\{f\}_n|<0{,}85084$.
Proofs of the Krzyz conjecture with all cases of equality were given by
Mira~\cite[Theorem~1, p.~1]{Mira} and T.~Zhang~\cite[\S\,1.1, Conjecture~1.1, p.~1, proof on p.~4]{Zhang}.
The properties of the extremals themselves were studied by I.~Efraimidis et al.~\cite{Efraimidis}
and S.~F.~MacDonald~\cite{MacDonald}.
We return to their two uniqueness criteria after introducing the supporting polynomial.

In another paper by the author~\cite{Classification} the question of the global maximum is considered
in connection with the classification of local extremals in the topology of locally uniform convergence.
Both the present paper and~\cite{Classification} use a representation of the extremal in terms of Schwarz kernels
and inverse functions.
Here we need to select just one global extremal.
What additional condition should we impose on it?

We use the results of~\cite{Stupin}, where the uniqueness of the normalized global
extremal was studied on the set of functions of extremal type.
At the end of this section we show how to reduce this question to finding the smallest modulus
of the constant term among all global extremals.

First, using two variations modeled on those in~\cite{Mira,Zhang}, we select an
extremal $f$
for which we can find a convenient contour of integration
in the Cauchy formula for the coefficient $\{f\}_n$.
We then use two integral identities of Zhang~\cite[\S\,2.3, Lemma~2.1]{Zhang}
and a comparison on an arbitrary interval due to Mira~\cite[\S\,5, Proposition~7, formula~(18)]{Mira}.
Proposition~7 describes the intervals on which equality holds identically.
We show that equality at a single interior point suffices to determine such an interval.
This will give us the sharp bound for the coefficient and all cases of equality.

\subsection{Normalization and representation of extremal functions}
Since the set $B$ is invariant under rotations in the plane
of the variable $w$ ($w=f(z)$), we may restrict attention to functions for which $f(0)>0$.
Since $0<\{f\}_0\leqslant1$, we can set $\{f\}_0=e^{-t}$, where $t\in[0,+\infty)$.
Denote the corresponding subclasses by $B_t$.
Let $B_+\coloneqq\bigcup\limits_{t>0}B_t$.
Set $t(f)\coloneqq-\ln|f(0)|$ for every function $f\in B$.

Both the class $B$ and the functional $|\{f\}_n|$ are invariant under rotations
in the planes of the variables $z$ and $w$ ($w=f(z)$).
Hence, if $f$ is an extremal function for the Krzyz problem for the coefficient of order $n$,
we may assume without loss of generality that $\{f\}_0>0$ and $\{f\}_n>0$.
Indeed, replacing $f(z)$ by $e^{i\theta}f(e^{i\varphi}z)$ multiplies the coefficient $\{f\}_k$
by $e^{i(\theta+k\varphi)}$.
First choose $\theta$ for $k=0$ and then $\varphi$ for $k=n$.
This preserves the parameter $t(f)$.
We call an extremal for which $\{f\}_0>0$ and $\{f\}_n>0$ \emph{normalized}.

Since $m_n>0$, an extremal function is nonconstant.
By the maximum modulus principle, $|f(0)|<1$.
Hence $t(f)>0$.

\smallskip
We recall the definitions and results of~\cite{Stupin} that we need.
In contrast to the present paper, in~\cite{Stupin} an extremal by default means a local
extremal in the topology $\tau_{B_+}$ introduced in~\cite[\S\,4]{Stupin}.

We call a function $f\in B_+$ \emph{locally extremal} for order $n$ in the topology $\tau_{B_+}$
if the functional $u\mapsto|\{u\}_n|$ on $B_+$ attains a local maximum at $f$
in this topology.
The topology of locally uniform convergence was used in~\cite{Stupin} to prove the existence of
a global extremal.

The set of functions $h$ holomorphic in the disk $\Delta$, normalized by $h(0)>0$ and having
positive real part there,
will be denoted by $C$ and called the \emph{Caratheodory class}.

Fix $t>0$.
We denote the set of functions $h$ in $C$ normalized by $h(0)=t$ by $C_t$ and call it
the \emph{normalized Caratheodory class}, or simply the \emph{Caratheodory class} when there is no risk of
confusion.
Note that $C=\bigcup\limits_{t>0}C_t$.
Denote the subsets of polynomials of degree $n$ in $C$ and $C_t$ by $C^n$ and $C_t^n$, respectively.

What do neighborhoods of a function look like in the topology $\tau_{B_+}$?
Let $f\in B_+$ and $t\coloneqq-\ln f(0)$.
Write $f$ in the form $f=e^{-tg}$, where $g\in C_1$.
To do this, it suffices to choose the branch of the logarithm that is real at the origin
and set $g\coloneqq-\frac1t\ln f$.
The quantity $t$ can vary in an ordinary neighborhood on the positive half-axis.
In place of $g$ we take the initial portions of all line segments in $C_1$ starting at $g$.
More precisely, a neighborhood base at $f$ consists of sets of functions
\[
 \exp\bigl(-s((1-\lambda)g+\lambda u)\bigr),
 \qquad
 s>0,
 \quad
 |s-t|<\delta,
 \quad
 u\in C_1,
 \quad
 0\leqslant\lambda<\varepsilon,
\]
where $\delta>0$, $0<\varepsilon<1$ (see~\cite[\S\,4]{Stupin}).

\smallskip
For $\zeta\in\overline\Delta$ and $z\in\Delta$ set
\[
 K(\zeta,z)\coloneqq\frac{1+\zeta z}{1-\zeta z}.
\]
For $\zeta\in\partial\Delta$ the function $K(\zeta,\cdot)$ is called the \emph{Schwarz kernel}.
We need the representation
    \begin{equation}
        \label{eq:Stupin:B_t_extremal_h}
        h(z)
        \coloneqq
        \sum\limits_{j=1}^m \alpha_j\frac{1+z_j z}{1-z_j z}.
    \end{equation}

We state Corollary~5.1 of~\cite[\S\,5]{Stupin}.

\begin{Corollary}
    \label{cor:Stupin:B_t_extremal_Th}
Let $n\in\mathbb{N}$, let the function $f\in B_+$ be locally extremal for order $n$
in the topology $\tau_{B_+}$, and let $\{f\}_n>0$
and $t\coloneqq -\ln\{f\}_0$.
Then there exist numbers $m\leqslant n$, $\alpha_j>0$, $j=1,\ldots,m$, $\sum\limits_{j=1}^m\alpha_j=t$, and numbers
$z_j\coloneqq e^{i\varphi_j}$, $j=1,\ldots,m$, $0\leqslant\varphi_1<\ldots<\varphi_m<2\pi$ such that
$f(z)=e^{-h(z)}$, where $h$ is given by~\eqref{eq:Stupin:B_t_extremal_h}.
\end{Corollary}
Denote by $\mathfrak B(n)$ the set of functions $f=e^{-h}$, $\{f\}_n>0$,
where $h$ has the form~\eqref{eq:Stupin:B_t_extremal_h}, $1\leqslant m\leqslant n$,
$\alpha_j>0$, $z_j\coloneqq e^{i\varphi_j}$, $j=1,\ldots,m$, $0\leqslant\varphi_1<\ldots<\varphi_m<2\pi$.

Denote by $\mathfrak E(n)$ the subset of $\mathfrak{B}(n)$ consisting of functions
locally extremal for order $n$ on $B_+$ in the topology $\tau_{B_+}$.

After normalization by rotations in the planes of the variables $z$ and $w$, a global extremal
belongs to $B_+$ and remains a global extremal.
Since $B_+\subset B$, it also maximizes on $B_+$ the functional $u\mapsto|\{u\}_n|$.
It is therefore locally extremal in the topology $\tau_{B_+}$.
By Corollary~\ref{cor:Stupin:B_t_extremal_Th} it belongs to $\mathfrak B(n)$.
Hence it belongs to $\mathfrak E(n)$.

\subsection{Functions of extremal type}
Let $f\in\mathfrak B(n)$.
Consider the polynomial
\[
 H(z)\coloneqq H_{f,n}(z)\coloneqq\{f\}_n+2\{f\}_{n-1}z+\ldots+2\{f\}_0z^n.
\]

To explain which property of this polynomial interests us, we recall one more definition.
Denote by $\mathbb E(n)$ the subset of $\mathfrak{B}(n)$ consisting of functions $f$ for which
$H\in C^n$ and $\operatorname{Re}{H(z_j)}=0$, $j=1,\ldots,m$, where $m\in\{1,\ldots,n\}$.
We call the functions $f\in\mathbb E(n)$ \emph{functions of extremal type in the Krzyz problem for the coefficient of
order $n$}
or simply \emph{functions of extremal type} when there is no risk of confusion.

If $f\in\mathbb E(n)$, then the entire image of the circle $\partial\Delta$ under $w=H(z)$
lies in the closed right half-plane, and the points $H(z_j)$ lie on the imaginary axis.
Indeed, $\re H>0$ in $\Delta$ and $H$ is continuous in $\overline\Delta$.
Thus the imaginary axis is a supporting line of the convex hull of the curve $H(\partial\Delta)$.
It is in this sense that we call $H$ the \emph{supporting polynomial} of the function of extremal type $f$
(see~\cite[\S\,8, p.~24, after Corollary~8.1]{Stupin}).
The points $z_j$ corresponding to the points of contact also determine the poles $\overline{z_j}$
of the function $h$ in the representation~\eqref{eq:Stupin:B_t_extremal_h}.

\smallskip
What can we say about a normalized global extremal if the number $m$ of kernels equals $n$?
Recall that $h\coloneqq-\ln f$, $h(0)=t$.
For $n\geqslant3$ each of the conditions
\[
 H(z_1)=\ldots=H(z_n),
 \qquad
 |\{h\}_n|=2t
\]
is then equivalent to the equality $f(z)=F(-z^n,1)$
(see~\cite[\S\,5.6, Theorem~3, p.~18--19]{Efraimidis}
and~\cite[\S\,2, Theorem~4, parts~(6)--(7), p.~5]{MacDonald}).
We shall dispense with the assumption $m=n$ in the proof below.

Equality of the values of the supporting polynomial is related to the following problem for a Caratheodory polynomial.
If the leading coefficient of the polynomial $H\in C^n$ is positive and all $n$ roots lie on the circle,
then the polynomial equals $H(0)(1+z^n)$ (see~\cite[\S\,7, Theorem~5]{StupinRiesz}).
In~\cite[Lemma~2, p.~19--20]{Efraimidis} a polynomial of degree $n$ with positive leading coefficient
and positive real part in $\Delta$ may have a complex constant term.
If the polynomial takes the same purely imaginary value at $n$ distinct points of the circle,
then these points divide the circle into equal arcs.

\smallskip
We state Theorems~8.1, 6.2 and~17.1 of~\cite[\S\S\,8, 6, 17]{Stupin} in that order.

\begin{Theorem}%
    \label{th:Stupin:localExtremalIsExtremalType}
Let $n\in\mathbb N$.
Every function in $\mathfrak E(n)$ is a function of extremal type, that is,
    $\mathfrak E(n)\subset\mathbb E(n)$.
\end{Theorem}

By Corollary~13.2 of~\cite[\S\,13]{Stupin} the reverse inclusion $\mathbb E(n)\subset\mathfrak E(n)$ also holds.
Thus every function of extremal type is locally extremal on $B_+$ in the topology $\tau_{B_+}$.
The question of local extremality in the topology of locally uniform convergence
is considered separately in~\cite[\S\,14]{Stupin}.
Note that we shall not need the reverse inclusion to prove the Krzyz conjecture.

\begin{Theorem}%
    \label{th:Stupin:f_n_ge_2f_0}
Let $n\in\mathbb{N}$, $f\in\mathfrak E(n)$. Then
    \begin{equation}
        \label{eq:Stupin:f_n_ge_2f_0}
        \{f\}_n\geqslant 2\{f\}_0.
    \end{equation}
\end{Theorem}

\begin{Theorem}%
    \label{th:Stupin:uniqunessOfExtremalFunctionInB}
Let $n\in\mathbb{N}$.
A unique function $f$ in $\mathbb E(n)$ satisfies
$\{f\}_n=2\{f\}_0$, and $f(z)=F(-z^n,1)$, where $F$ is given by~\eqref{eq:Stupin:BExtrF}.
\end{Theorem}

\subsection{Uniqueness of the normalized global extremal}
What difficulty arises when we pass from the coefficient bound to the description of all extremals?
We reproduce Remark~17.1 from~\cite[\S\,17]{Stupin}.

\begin{Remark}
    \label{rem:krzyzEquality}
Suppose we know that $f\in\mathfrak E(n)$ is a global extremal and $\{f\}_n=\frac2e$.
To complete the proof of the Krzyz conjecture for order $n$ we must also show
that equality $\{f\}_n=\frac2e$ is possible only for the function $f(z)=F(-z^n,1)$.
By Theorem~\ref{th:Stupin:localExtremalIsExtremalType} the function $f$
belongs to $\mathbb E(n)$.
Theorem~\ref{th:Stupin:uniqunessOfExtremalFunctionInB}
ensures this uniqueness only under the additional
condition $\{f\}_n=2\{f\}_0$, which we have yet to establish.
Theorem~\ref{th:Stupin:f_n_ge_2f_0} yields only the inequality $\{f\}_0\leqslant\frac1e$.
By Theorem~\ref{th:Stupin:uniqunessOfExtremalFunctionInB} equality $\{f\}_0=\frac1e$
holds if and only if $f(z)=F(-z^n,1)$.
\end{Remark}

Thus, if $m_n=\frac2e$, then by Theorem~\ref{th:Stupin:f_n_ge_2f_0}
each normalized global extremal $f$
satisfies the inequality
\[
 \{f\}_0\leqslant\frac1e.
\]
Since $\{f\}_0=e^{-t(f)}$, we have $t(f)\geqslant1$.
As normalization of an extremal preserves the parameter $t(f)$, we have $t(f)\geqslant1$
for every global extremal $f$.

Thus, by Theorems~\ref{th:Stupin:localExtremalIsExtremalType}
and~\ref{th:Stupin:uniqunessOfExtremalFunctionInB},
to complete the proof of the Krzyz conjecture under the assumption $m_n=\frac2e$
it remains to show that $t(f)=1$ for each global extremal $f$.
For this it suffices, for example, to prove the reverse inequality $t(f)\leqslant1$
for a global extremal $f$ with the largest value of the parameter $t$.

We shall therefore solve two problems simultaneously.
In \S\,\ref{sec:extremalChoice} we select a global extremal $f$ with the largest value of the parameter $t$.
In \S\,\ref{sec:krzyzProof} we prove that $m_n=\frac2e$ and $t(f)=1$.

\section{Choosing an extremal function}
\label{sec:extremalChoice}
Our goal in this section is to select a global extremal $f$ for the Krzyz problem of order $n$
with the largest possible value of the parameter $t$.
As in the first section, we normalize it by requiring $\{f\}_0>0$ and $\{f\}_n>0$.

\subsection{Choosing the contour of integration}
To estimate the coefficient $\{f\}_n$ we use the Cauchy integral formula
\begin{equation}\label{eq:contourCauchy}
 \{f\}_n=\frac{1}{2\pi i}\int\limits_\gamma\frac{f(z)}{z^n}\frac{dz}{z},
\end{equation}
where $\gamma$ is a positively oriented simple closed rectifiable contour
bounding a domain $D_\gamma$ containing the origin.
Formula~\eqref{eq:contourCauchy} holds for any function $f$ holomorphic in $\overline{D_\gamma}$,
including the case $n=0$.
From now on we assume that $n\in\mathbb N$ and that $f$ does not vanish in $\overline{D_\gamma}$.

Let
\begin{equation}\label{eq:defGn}
 G_n(z)\coloneqq\frac{z^n}{f(z)}.
\end{equation}
We seek a contour of integration $\gamma$ on which $|G_n(z)|=1$.

Let us explain the geometric meaning of this problem.
By the maximum modulus principle,
\[
 |G_n(z)|<1,
 \qquad
 z\in D_\gamma.
\]
Since the only zero of $G_n$ in $D_\gamma$ is a zero of multiplicity $n$ at $z=0$,
the argument principle gives
\[
 \Delta_\gamma\arg G_n(z)=2\pi n.
\]
Since $|G_n(z)|=1$ on $\gamma$, the winding number of $G_n(\gamma)$ about any point of the disk $\Delta$ is $n$.
Thus we seek a domain $D_\gamma$ containing the origin
which $G_n$ maps onto the $n$-sheeted unit disk.

Let us explain the purpose of this choice of contour.

\begin{Lemma}\label{lem:contourCoefficient}
Let $n\in\mathbb N$, let $\gamma$ be a positively oriented simple closed rectifiable contour
bounding a domain $D_\gamma$ containing the origin,
and let $f$ be holomorphic and nonvanishing in $\overline{D_\gamma}$.
If the function $G_n$ defined by~\eqref{eq:defGn} satisfies
$|G_n(z)|=1$ on $\gamma$, then
\[
 \{f\}_n=\frac1\pi\int\limits_\gamma\overline{G_n(z)}\,d\arg z.
\]
\end{Lemma}

\begin{proof}
Fix a number $n$, a contour $\gamma$ and a function $f$ satisfying the hypotheses of the lemma.
Consider the integral in~\eqref{eq:contourCauchy}.
By~\eqref{eq:defGn} and the hypothesis of the lemma, on the contour $\gamma$ we have
\begin{equation}\label{eq:contourBoundary}
 \frac{f(z)}{z^n}=\frac1{G_n(z)}=\overline{G_n(z)}.
\end{equation}

On the other hand, by~\eqref{eq:defGn} the function $G_n$ is holomorphic in $\overline{D_\gamma}$ and $G_n(0)=0$.
Applying~\eqref{eq:contourCauchy} to the constant term of $G_n$, we obtain
\[
 0=G_n(0)=\{G_n\}_0
 =\frac1{2\pi i}\int\limits_\gamma\frac{G_n(z)}{z^0}\frac{dz}{z}
 =\frac1{2\pi i}\int\limits_\gamma G_n(z)\,\frac{dz}{z}.
\]
Taking complex conjugates and changing the signs on both sides of the resulting equation, we obtain
\begin{equation}\label{eq:contourZero}
 0=\frac1{2\pi i}\int\limits_\gamma\overline{G_n(z)}\,\frac{d\bar z}{\bar z}.
\end{equation}

Subtracting from~\eqref{eq:contourCauchy} the equality~\eqref{eq:contourZero}
and using~\eqref{eq:contourBoundary} and the identity
\[
    \frac{dz}{z}-\frac{d\bar z}{\bar z}=2i\,d\arg z,
\]
we obtain
\begin{equation*}
    \{f\}_n
    =
    \frac1{2\pi i}\int\limits_\gamma\overline{G_n(z)}
    \left(\frac{dz}{z}-\frac{d\bar z}{\bar z}\right)
    =
    \frac1\pi\int\limits_\gamma\overline{G_n(z)}\,d\arg z.
\end{equation*}
This proves the lemma.
\end{proof}

\smallskip
With this choice of contour $\gamma$ the representation~\eqref{eq:contourCauchy}
for $\{f\}_n$ no longer involves the differential $d\ln|z|$.

If, in addition, every ray from the origin intersects the contour $\gamma$
at exactly one point, then setting
\[
 z=r(\varphi)e^{i\varphi},
 \qquad
 G_n(z)=e^{i\psi(\varphi)},
\]
we obtain
\[
 \{f\}_n=\frac1\pi\int\limits_0^{2\pi}e^{-i\psi(\varphi)}\,d\varphi.
\]
In particular,
\[
 \re\{f\}_n=\frac1\pi\int\limits_0^{2\pi}\cos\psi(\varphi)\,d\varphi.
\]

\smallskip
Let us outline the construction of such a contour $\gamma$.

By Corollary~\ref{cor:Stupin:B_t_extremal_Th}, after normalization a global extremal $f$
has the form $f=e^{-h}$, where $h$ is given by~\eqref{eq:Stupin:B_t_extremal_h}.
Extend $h$ meromorphically to the entire plane by~\eqref{eq:Stupin:B_t_extremal_h}
and $f$ by the equality $f=e^{-h}$ away from the poles of $h$.
Let $|z|=1$ and $z\ne\overline{z_j}$ for $j=1,\ldots,m$.
Then for each $j$ we have
\[
 \re K(z_j,z)=\frac{1-|z_jz|^2}{|1-z_jz|^2}=0.
\]
Hence, by~\eqref{eq:Stupin:B_t_extremal_h} and~\eqref{eq:defGn},
\[
 |f(z)|=e^{-\re h(z)}=1,
 \qquad
 |G_n(z)|=\frac{|z|^n}{|f(z)|}=1.
\]
Thus, except for finitely many points, the unit circle
lies on the level curve $|G_n(z)|=1$.

We cannot use the unit circle itself as the contour of integration,
since the poles of $h$ are essential singularities of $f$.
Let us try to bypass each such point along an arc of the level curve $|G_n(z)|=1$
lying inside the unit disk.

At which points can such an arc leave the unit circle and return to it?

If $G_n'(z_0)\neq0$, then in some neighborhood of $z_0\in\partial\Delta$ the function $G_n$ is univalent
and hence the level curve $|G_n(z)|=1$ in this neighborhood consists of a single analytic arc
coinciding with an arc of the unit circle.
Thus only critical points of $G_n$ can serve as endpoints of the desired arcs.

How many such points do we need?
Imagine bypassing each of the $m$ poles of $h$ along a separate arc.
Moving counterclockwise from one pole to the next, we must first return
to the circle and then leave it again to enter the disk.

\begin{center}
\begin{tikzpicture}[x=1.13cm,y=1.13cm,>=stealth,font=\small]
 \draw[densely dashed] (0:3.5) arc (0:180:3.5);
 \draw[very thick,blue!55!black] (0:3.5) arc (0:8:3.5)
  .. controls (8:1.55) and (63:1.55) .. (63:3.5)
  arc (63:117:3.5)
  .. controls (117:1.55) and (172:1.55) .. (172:3.5)
  arc (172:180:3.5);
 \draw[->,very thick,blue!55!black] (83:3.5) arc (83:97:3.5);
 \fill (63:3.5) circle (1.6pt) node[above right] {$A$};
 \fill (117:3.5) circle (1.6pt) node[above left] {$B$};
 \draw[fill=white] (35:3.5) circle (2pt) node[right=3pt] {$\overline{z_j}$};
 \draw[fill=white] (145:3.5) circle (2pt) node[left=3pt] {$\overline{z_k}$};
 \node at (0,3.12) {$\gamma$};
 \fill (0,0) circle (1.1pt) node[below] {$0$};
\end{tikzpicture}\par\nopagebreak
{\small Bypassing two adjacent poles of $h$ (schematic).
At $A$ the detour around $\overline{z_j}$ ends,
and at $B$ the detour around $\overline{z_k}$ begins.}
\end{center}

If $A$ and $B$ coincide, the two arcs share an endpoint.
As we shall see from Lemmas~\ref{lem:betweenPoles} and~\ref{lem:graph}, this case corresponds to a double zero of
$G_n'$.
Thus on each of the $m$ intervals between adjacent poles we need two zeros of $G_n'$
counted with multiplicity.
For $m=1$ the interval is the entire circle with its only pole removed.

Yet $G_n'$ has exactly $2m$ zeros in the entire plane away from the origin, counted with multiplicity
(Lemma~\ref{lem:symmetry} and equality~\eqref{eq:criticalQ}).
This is why we need all these zeros for our construction.
Two questions remain.
Can we choose an extremal so that all $2m$ zeros lie on the circle?
If so, how are they distributed between the poles?

We answer the first question in Theorem~\ref{th:extremalChoice}.
We show that among the global extremals with the largest value of the parameter $t$
we can choose a function $f$ for which all nonzero critical points of $G_n$
lie on the unit circle.
We answer the second question in Lemma~\ref{lem:betweenPoles} after passing to the upper half-plane.

\subsection{Critical points of \texorpdfstring{$G_n$}{Gn}}
After normalization every global extremal belongs to $\mathfrak B(n)$.
Thus to find $m_n$ it suffices to consider the functions
\begin{equation}\label{atoms}
 v=e^{-ia-h},
 \qquad
 h=\sum\limits_{j=1}^m\alpha_j K(z_j,\cdot),
 \qquad
 a\in\R,
 \qquad
 1\leqslant m\leqslant n,
\end{equation}
where $\alpha_j>0$ and the points $z_j\in\partial\Delta$ are pairwise distinct.
Denote the set of these functions by $\mathcal G_n$.
When varying the parameters we also allow rotations in the plane of the variable $w$.
Since $\re K(z_j,z)>0$ for $z\in\Delta$, we have $\mathcal G_n\subset B$.

Set
\[
 t(v)\coloneqq-\ln|v(0)|=\sum\limits_{j=1}^m\alpha_j.
\]
By the definition of $m_n$, for every function $v\in\mathcal G_n$ we obtain
\[
 \re\{v\}_n\leqslant|\{v\}_n|\leqslant m_n.
\]
A normalized global extremal belongs to $\mathcal G_n$ and turns both inequalities into equalities.
Consequently,
\[
 \max\limits_{v\in\mathcal G_n}\re\{v\}_n=m_n.
\]

Let us return to counting critical points.
The function $v$ has essential singularities at the poles of $h$.
Logarithmic differentiation eliminates the exponential in~\eqref{atoms},
so to count the zeros it suffices to consider a rational function.

Fix $v\in\mathcal G_n$.
Set $D\coloneqq z\,\frac{d}{dz}$.
The logarithmic derivative of $\frac{z^n}{v(z)}$ multiplied by $\frac zn$ equals
\begin{equation}\label{Q}
 Q\coloneqq1-\frac{Dv}{nv}=1+\frac{Dh}{n}
 =
 1+\frac2n\sum\limits_{j=1}^m\frac{\alpha_jz_jz}{(1-z_jz)^2}.
\end{equation}

Let us explain why we are interested in the zeros of $Q$.
For $v=f$ away from the poles of $h$ and the point $z=0$, we obtain from~\eqref{Q}
\begin{equation}\label{eq:criticalQ}
 Q(z)=\frac{zG_n'(z)}{nG_n(z)}.
\end{equation}
At these points $G_n(z)\ne0$.
Thus the zeros of $Q$ coincide with the nonzero critical points of $G_n$,
and the multiplicities of the zeros of $Q$ and $G_n'$ coincide.

After a change of variable $Q$ coincides with the derivative considered by Zhang
in~\cite[\S\,2.1, formula~(2.2)]{Zhang}.
First we determine how the zeros of $Q$ are situated relative to the unit circle.
\begin{Lemma}\label{lem:symmetry}
The function $Q$ is meromorphic on the Riemann sphere, $Q(0)=Q(\infty)=1$.
It satisfies the symmetry relation
\begin{equation}\label{reflection}
 Q\left(\frac1{\bar z}\right)=\overline{Q(z)}.
\end{equation}
It has exactly $2m$ zeros counted with multiplicity.
If $Q$ has no zeros in $\Delta$, then all its zeros lie on $\partial\Delta$.
\end{Lemma}

\begin{proof}
Let $v$ have the form~\eqref{atoms}.
Representation~\eqref{Q} shows that $Q$ is rational.
All terms of the sum in~\eqref{Q} vanish at $z=0$ and $z=\infty$.
Hence $Q(0)=Q(\infty)=1$.
The only poles of $Q$ are the points $\overline{z_j}$, $j=1,\ldots,m$.
They are all double since exactly one term has a pole at each of these points.
Hence the number of zeros of $Q$ counted with multiplicity equals $2m$.

Since $|z_j|=1$, for $z\ne0$, $z\ne\overline{z_j}$
\[
 \frac{z_j\bar z}{(\bar z-z_j)^2}
 =
 \frac{\overline{z_j}\bar z}{(1-\overline{z_j}\bar z)^2}
 =
 \overline{\frac{z_jz}{(1-z_jz)^2}}.
\]
Substituting $\frac1{\bar z}$ for $z$ in~\eqref{Q} and simplifying the fractions, we obtain~\eqref{reflection}.
Thus each zero outside the closed disk has a counterpart inside the disk.
\end{proof}

\subsection{Two auxiliary rational functions}

Let $\rho\in\Delta\setminus\{0\}$.
We construct two rational functions $b_1$ and $b_2$ with the following properties.
\begin{enumerate}
\item Each function has exactly two poles on the Riemann sphere, both simple, at $\rho$ and $\frac1{\bar\rho}$.
\item Both functions take real values on the unit circle.
\item The sum of their squares is identically one.
\end{enumerate}

The points $\rho$ and $\frac1{\bar\rho}$ are symmetric with respect to the unit circle.
We map them to zero and infinity while preserving the circle.
For this we use the following automorphism of the unit disk
\begin{equation}\label{eq:betaVariation}
 \beta(z)\coloneqq\frac{z-\rho}{1-\bar\rho z}.
\end{equation}
Indeed, by~\eqref{eq:betaVariation} we obtain
\[
 \beta(\rho)=0,
 \qquad
 \beta\left(\frac1{\bar\rho}\right)=\infty,
 \qquad
 |\beta(z)|=1
 \quad
\text{for }
 \quad
 |z|=1.
\]

Which rational function with simple poles at zero and infinity
maps the unit circle onto a real line segment?
One such function is the Joukowski function
\begin{equation}\label{eq:joukowski}
 J(w)\coloneqq\frac12\left(w+\frac1w\right).
\end{equation}
For $w=e^{i\theta}$ it gives the abscissa of $w$.
To obtain the ordinate of the same point, rotate it through the angle $-\frac\pi2$.
By~\eqref{eq:joukowski}
\[
 J(e^{i\theta})=\cos\theta,
 \qquad
 J(-ie^{i\theta})=\cos\left(\theta-\frac\pi2\right)=\sin\theta.
\]

\begin{center}
\begin{tikzpicture}[scale=1.35,>=stealth,font=\small]
 \draw (0,0) circle (1);
 \draw[->] (-1.15,0)--(1.25,0) node[right] {$\re w$};
 \draw[->] (0,-1.15)--(0,1.22) node[above] {$\im w$};
 \draw[blue!65!black,thick] (57:1)--(0,0)--(-33:1);
 \draw[->,blue!65!black] (57:.45) arc (57:-33:.45);
 \draw[dashed] (57:1)--({cos(57)},0);
 \draw[dashed] (-33:1)--({cos(33)},0);
 \fill (57:1) circle (1pt) node[above right] {$w$};
 \fill (-33:1) circle (1pt) node[below right] {$-iw$};
 \node[below left] at (0,0) {$0$};
\end{tikzpicture}\par\nopagebreak
{\small The projections of $w$ and $-iw$ onto the real axis give both coordinates of $w$.}
\end{center}

Returning to the variable $z$, set
\begin{equation}\label{eq:pairB}
 b_1\coloneqq J(\beta)=\frac{\beta+\frac1\beta}2,
 \qquad
 b_2\coloneqq J(-i\beta)=\frac{\beta-\frac1\beta}{2i}.
\end{equation}
By~\eqref{eq:betaVariation} the function $\beta$ has a simple zero at $\rho$
and a simple pole at $\frac1{\bar\rho}$.
Thus both poles of each function in~\eqref{eq:pairB} are simple and there are no other poles.
These functions are real on the circle since they give the coordinates of $\beta(z)$.
It remains to verify the last condition on the entire Riemann sphere.
From~\eqref{eq:pairB} we obtain the identity
\begin{equation}\label{eq:pairIdentity}
 b_1^2+b_2^2
 =
 \frac14\left(\left(\beta+\frac1\beta\right)^2-\left(\beta-\frac1\beta\right)^2\right)=1.
\end{equation}

\subsection{Two variations of \texorpdfstring{$h$}{h}}

We construct two variations following those used by Mira in the proof of Proposition~3
(see~\cite[\S\,2, p.~4, ``Two Variations'']{Mira}) and by Zhang in the proof of Lemma~1.9
(see~\cite[\S\,2.1, formulas~(2.4)--(2.7)]{Zhang}).
We need to know in advance how the parameter $t$ changes under each variation.

Suppose that $Q$ has a zero $\rho$ in $\Delta$.
Then $\rho\ne0$ since $Q(0)=1$.
By~\eqref{reflection} the function $Q$ also has a zero at $\frac1{\bar\rho}$.
Thus the zeros of $Q$ cancel both poles of each of the functions $b_1$ and $b_2$ constructed above.
On the circle away from the poles of $Q$ the products $ib_1Q$ and $ib_2Q$ are purely imaginary.
The function $ia+h$ in~\eqref{atoms} has the same property.
Can we vary the parameters in~\eqref{atoms} so that the derivative of $ia+h$
with respect to the variation parameter coincides with a prescribed rational function?

\smallskip
Fix a function $v$ of the form~\eqref{atoms}.
Choose $\varphi_j\in\R$ so that $z_j=e^{i\varphi_j}$.
We vary the numbers $a$, $\alpha_j$ and $\varphi_j$ along a straight line.
A dot denotes differentiation with respect to the parameter of this line at the initial point.
Since $\alpha_j>0$ and the points $z_j$ are pairwise distinct, small changes are admissible in both directions.

Set $K_j\coloneqq K(z_j,\cdot)$.
Recall that $D\coloneqq z\frac d{dz}$.
Since $\frac{\partial K_j}{\partial\varphi_j}=iDK_j$, we have
\begin{equation}\label{eq:firstVariation}
 u\coloneqq i\dot a+\dot h
 =
 i\dot a+\sum\limits_{j=1}^m(\dot\alpha_j K_j+i\alpha_j\dot\varphi_j DK_j).
\end{equation}
We call $u$ the \emph{first variation} of $ia+h$.
Substituting $z=0$, we obtain
\begin{equation}\label{eq:tSpeed}
 \dot t=\sum\limits_{j=1}^m\dot\alpha_j=\re u(0).
\end{equation}

\begin{Lemma}\label{lem:firstVariation}
For a rational function to be a first variation it is necessary and sufficient
that all its poles on the Riemann sphere be among the points $\overline{z_j}$,
that their orders be at most two and that elsewhere on the circle
the real part of the function vanish.
\end{Lemma}
\begin{proof}
Fix the points $z_j$ and the parameters $\alpha_j$ in~\eqref{atoms}.
On the unit circle away from the poles, $K_j$ is purely imaginary and $DK_j$ is real
by the equality
\[
 DK_j(z)=\frac{2z_jz}{(1-z_jz)^2}=-\frac2{|1-z_jz|^2}.
\]
Necessity now follows from~\eqref{eq:firstVariation}.

Suppose the conditions of the lemma hold.
How do we find the velocities in~\eqref{eq:firstVariation}?
All the fractions in question can be written with the common denominator
\[
 \prod\limits_{j=1}^m(1-z_jz)^2.
\]
The degree of the numerator does not exceed $2m$ since there is no pole at infinity.
Hence the space of fractions with this denominator and numerators of degree at most $2m$
has dimension $2m+1$ over $\mathbb C$.

This is the number of functions in the system
\[
 i,
 \quad
 K_1,\ldots,K_m,
 \quad
 iDK_1,\ldots,iDK_m.
\]
They are linearly independent.
Indeed, at $\overline{z_j}$ only $iDK_j$ has a double pole.
Thus in a linear combination vanishing identically the coefficient of $iDK_j$ is zero.
Comparing the principal parts at the simple poles gives the same conclusion for $K_j$.
Only a constant remains, and it too vanishes.

Expand the given function in this basis.
Taking conjugates on the circle changes the sign of both the left-hand side and each basis function.
Hence the conjugate coefficients give the same expansion.
By uniqueness of the expansion all the coefficients are real.
Since $\alpha_j>0$, relation~\eqref{eq:firstVariation} determines all the velocities.
\end{proof}

\subsection{The second derivative of the coefficient}

Why do we need two variations?
At a maximum the second derivative of the real part of the coefficient in each direction is nonpositive.
If we can find the sum of these derivatives in two directions, we need not find each separately.

First we compute the second derivative in an arbitrary direction.
In~\eqref{eq:firstVariation} the quantities $\dot\alpha_j$ and $\dot\varphi_j$ are constant along the line.
Hence
\[
 \ddot h
 =
 \sum\limits_{j=1}^m
 \left(2i\dot\alpha_j\dot\varphi_j DK_j-\alpha_j\dot\varphi_j^2D^2K_j\right).
\]
We can factor the operator $D$ out of each term.
Set
\begin{equation}\label{eq:auxVariation}
 g\coloneqq n\sum\limits_{j=1}^m
 \left(2i\dot\alpha_j\dot\varphi_j K_j-\alpha_j\dot\varphi_j^2DK_j\right).
\end{equation}
Then $\ddot h=\frac1nDg$.
The reason for the factor $n$ will become clear when we compute the coefficient of order $n$.

\begin{Lemma}\label{lem:secondVariation}
For any direction of linear variation of the parameters in~\eqref{atoms} we have
\begin{equation}\label{eq:secondVariation}
 \{\ddot v\}_n=\{v(u^2-Qg)\}_n,
\end{equation}
where the left-hand side is the second derivative of the coefficient $\{v\}_n$.
Each pole of $u^2-Qg$ has order at most two.
\end{Lemma}
\begin{proof}
Fix the function $v$ and the direction of variation.
By the Cauchy formula on the circle $|z|=\frac12$ we may differentiate the coefficient twice
under the integral sign since both derivatives are jointly continuous in the variables.
From~\eqref{atoms} and~\eqref{eq:firstVariation} we obtain $\dot v=-vu$, whence
\[
 \ddot v=v\left(u^2-\frac1nDg\right).
\]
How can we eliminate the derivative $Dg$?
By~\eqref{Q} we obtain $Dv=n(1-Q)v$.
Hence
\[
 \{vDg\}_n=\{D(vg)\}_n-\{gDv\}_n
 =
 n\{vg\}_n-n\{(1-Q)vg\}_n=n\{Qvg\}_n.
\]
Substitution into the expression for $\{\ddot v\}_n$ gives~\eqref{eq:secondVariation}.

At $\overline{z_j}$ only $K_j$ and $DK_j$ among the kernels and their derivatives have poles.
By~\eqref{eq:firstVariation}, \eqref{Q} and~\eqref{eq:auxVariation}
all terms of orders four and three in $u^2$ and $Qg$ occur in the same expression
\[
 -\alpha_j^2\dot\varphi_j^2(DK_j)^2+2i\alpha_j\dot\alpha_j\dot\varphi_j K_jDK_j.
\]
They cancel upon subtraction.
\end{proof}

\subsection{How to prescribe the change in \texorpdfstring{$t$}{t}}

Let us return to the two symmetric zeros of $Q$.
What should the first variations $u_1$ and $u_2$ be?
By~\eqref{eq:secondVariation} we are interested in the sum $u_1^2+u_2^2$.
Let us try to write it as the product of $Q^2$ and a fraction with poles at the chosen zeros.
In the sum of the two expressions $u^2-Qg$ we can then factor out $Q$.
This helps because by~\eqref{Q}
\begin{equation}\label{eq:vanishingQ}
 \{vQ\}_n=\{v\}_n-\frac1n\{Dv\}_n=0.
\end{equation}
It will remain to make the second factor constant.

\smallskip
By~\eqref{eq:pairIdentity} the sum of the squares of $ib_1Q$ and $ib_2Q$ equals $-Q^2$.
Moreover, by Lemma~\ref{lem:firstVariation} both functions are first variations.
We would also like the parameter $t$ to change at unit speed in one direction
and remain constant in the other.
By~\eqref{eq:tSpeed} it suffices to prescribe the values $1$ and $0$ of the first variations at zero.

We use the fact that $b_1+ib_2=\beta$ and $b_1-ib_2=\frac1\beta$ by~\eqref{eq:pairB}.
Each of these two functions has only one pole left.
A rational function equal to $1$ at zero with a single simple pole $c\ne0$ on the Riemann sphere has the form
$1+A\frac{z}{c-z}$.
For $A=2$ we recover the familiar fraction
\[
 k_c(z)\coloneqq\frac{c+z}{c-z}.
\]
Indeed, if $\sigma\coloneqq\frac1{\bar\rho}$, then expressing $z$ in terms of $\beta$
by~\eqref{eq:betaVariation}, we find
\begin{equation*}
 k_\sigma=\frac{1+|\rho|^2+2\bar\rho\beta}{1-|\rho|^2},
 \qquad
 k_\rho=-\frac{1+|\rho|^2+\frac{2\rho}\beta}{1-|\rho|^2}.
\end{equation*}
What makes the choice $A=2$ convenient?
On the unit circle away from the poles of the fractions, $\overline{k_\rho(z)}=-k_\sigma(z)$.
Thus their half-sum and their half-difference divided by $i$ are purely imaginary.
At the origin they equal $1$ and $0$, respectively.
We can now pass to the case $|\rho|=1$, where $\rho=\sigma$.
Unlike the expressions in terms of $\beta$, the fractions themselves are still defined away from their common pole.

\begin{Lemma}\label{lem:pairedVariations}
Let $\rho$ and $\sigma\coloneqq\frac1{\bar\rho}$ be two zeros of $Q$.
If $\rho=\sigma$, we assume that the zero has multiplicity at least two.
There exist two directions of linear variation of the parameters for which
\begin{equation}\label{eq:pairedVariations}
 \dot t_1=1,
 \qquad
 \dot t_2=0,
 \qquad
 \{\ddot v_1\}_n+\{\ddot v_2\}_n=0.
\end{equation}
If the zeros coincide, we may take the second direction to be zero.
\end{Lemma}
\begin{proof}
Fix the function $v$ and the indicated pair of zeros.
Set
\[
 u_1\coloneqq Q\frac{k_\rho+k_\sigma}2,
 \qquad
 u_2\coloneqq Q\frac{k_\rho-k_\sigma}{2i}.
\]
The poles of the fractions at $\rho$ and $\sigma$ are canceled by the zeros of $Q$.
Since $Q$ is real on the circle away from the poles, Lemma~\ref{lem:firstVariation}
shows that both functions are first variations.
By~\eqref{eq:tSpeed} we obtain the first two equalities in~\eqref{eq:pairedVariations}.
For $\rho=\sigma$ we obtain $u_2=0$.

Denote by $g_1$ and $g_2$ the functions in~\eqref{eq:auxVariation} corresponding to the chosen directions.
Since $u_1^2+u_2^2=Q^2k_\rho k_\sigma$, we have
\begin{equation}\label{eq:pairQuotient}
 \frac{(u_1^2-Qg_1)+(u_2^2-Qg_2)}Q
 =
 Qk_\rho k_\sigma-g_1-g_2.
\end{equation}
Let us verify that this fraction has no poles.
At $\rho$ and $\sigma$ we use the right-hand side of~\eqref{eq:pairQuotient}.
If the zeros are distinct, each cancels a simple pole of the product $k_\rho k_\sigma$.
If they coincide, they cancel a double pole.

At $\overline{z_j}$ consider the left-hand side of~\eqref{eq:pairQuotient}.
By Lemma~\ref{lem:secondVariation} the numerator has poles of order at most two,
while by~\eqref{Q} the denominator has double poles at these points.
Elsewhere, including at infinity, the right-hand side of~\eqref{eq:pairQuotient} is holomorphic.
Hence the quotient is constant.
Multiplying it by $vQ$ and extracting the coefficient of order $n$, we use~\eqref{eq:secondVariation}
and~\eqref{eq:vanishingQ} to obtain the last equality in~\eqref{eq:pairedVariations}.
\end{proof}

\subsection{Choosing a global extremal}

Let us return to the choice of an extremal.
By Lemma~\ref{lem:symmetry} it suffices to rule out zeros of $Q$ in $\Delta$.
For this we use the maximum condition.

Recall that on the set $\mathcal G_n$ of functions of the form~\eqref{atoms} we maximize
$\re\{v\}_n$, where $t(v)\coloneqq-\ln|v(0)|$.
Suppose that $Q$ has two symmetric zeros.
By Lemma~\ref{lem:pairedVariations} the sum of the second derivatives of $\re\{v\}_n$
in the two directions constructed above is zero.
At a maximum both derivatives are nonpositive, so both vanish.
There is no contradiction yet.

But in one direction $t$ changes at unit speed and in the other it remains constant.
Thus for the square of the parameter the sum of the second derivatives is two.
Let us add to $\re\{v\}_n$ a small positive multiple of $t^2$.
First we determine which property of this additional term we need.

\begin{Lemma}\label{lem:strictPerturbation}
Suppose that for fixed $m$ a function $v$ of the form~\eqref{atoms} gives a local maximum of
$\re\{v\}_n+p(t)$ with respect to all the parameters $a$, $\alpha_j$, $\varphi_j$.
If the real function $p$ is twice continuously differentiable in a neighborhood of $t=t(v)$
and $p''(t)>0$, then all zeros of $Q$ are simple and lie on $\partial\Delta$.
\end{Lemma}
\begin{proof}
Fix such a maximum.
If $Q$ has a zero off the circle, then by~\eqref{reflection} it also has the symmetric zero.
A multiple zero on the circle itself gives a pair of coincident zeros.
In either case Lemma~\ref{lem:pairedVariations} applies.
Since $t$ depends linearly on the parameters, by~\eqref{eq:pairedVariations}
the sum of the second derivatives of the functional in the two directions equals
\[
 \re\left(\{\ddot v_1\}_n+\{\ddot v_2\}_n\right)
 +p''(t)(\dot t_1^2+\dot t_2^2)=p''(t)>0.
\]
This contradicts the nonpositivity of both derivatives.
\end{proof}

\smallskip
Now for small $\varepsilon>0$ we seek the maximum of the functional
\begin{equation}\label{eq:perturbedM}
 \re\{v\}_n+\varepsilon t(v)^2
\end{equation}
on the set $\re\{v\}_n\geqslant\frac{m_n}2$.
As we shall see, the parameter $t(v)$ is bounded on this set.
If the inequality is strict at the maximum, then for a fixed number of terms
we can apply Lemma~\ref{lem:strictPerturbation}.

Mira~\cite[\S\,2, Proposition~3]{Mira} chooses a global extremal with the fewest terms
in the representation~\eqref{atoms}
and among such extremals maximizes the sum of the squared deviations of $\alpha_j$ from $\frac1n$.
Zhang in~\cite[formula~(2.1)]{Zhang} adds to $-\re\{v\}_n$ the quantity $\varepsilon e^{-t(v)}$.
Rotating the argument through $\frac\pi n$ changes the sign of $\re\{v\}_n$ and preserves $t(v)$.
Thus in our normalization the corresponding functional takes the form
$\re\{v\}_n+\varepsilon e^{-t(v)}$.
For equal values of $\re\{v\}_n$ our additional term $\varepsilon t(v)^2$
favors the function with the larger parameter $t$.
First, for each sufficiently small $\varepsilon>0$ we rule out zeros of $Q$ in the disk for a function
at which the functional~\eqref{eq:perturbedM} attains its maximum.
Then as $\varepsilon\to0+$ we pass to a global extremal and verify that its parameter $t$
is at least as large as that of any other global extremal.

Why do we need the largest parameter?
In the proof of the theorem of Mira and Zhang (Theorem~\ref{th:Krzyz})
we shall establish that $t=1$ for the chosen extremal.
If its parameter is the largest, then for any global extremal $f$ we obtain
\[
 |f(0)|=e^{-t(f)}\geqslant e^{-1}.
\]
We need this lower bound in \S\,\ref{sec:krzyzProof}.

\begin{Theorem}\label{th:extremalChoice}
Among the global extremals for the Krzyz problem of order $n$ there is a function $f$
with the largest parameter $t$ for which $f(0)>0$, $\{f\}_n=m_n$ and all zeros of the function
$Q$ defined by~\eqref{Q} for $v=f$ lie on $\partial\Delta$.
\end{Theorem}

\begin{proof}
Fix $n\in\mathbb N$.
In~\eqref{atoms} we bring the number of terms up to $n$ by adding terms with zero parameters.
We allow arbitrary $\alpha_j\geqslant0$ and coincident points $z_j\in\partial\Delta$.
By periodicity in $a$ we restrict attention to the segment $[0,2\pi]$.
Consider all such parameter tuples for which $\re\{v\}_n\geqslant\frac{m_n}{2}$.

On the circle $|z|=\frac12$ the real part of each Schwarz kernel is at least $\frac13$.
By the Cauchy estimate,
\[
 \frac{m_n}{2}\leqslant \re\{v\}_n\leqslant 2^n e^{-\frac{t(v)}3}.
\]
Hence $t(v)\leqslant A$ for some $A>0$.

By the Cauchy formula the coefficient $\{v\}_n$ depends continuously on the parameters.
Thus the set of tuples under consideration is closed.
It is compact since $0\leqslant\alpha_j\leqslant A$, $|z_j|=1$, $0\leqslant a\leqslant2\pi$.

Let $0<\varepsilon A^2<\frac{m_n}2$.
The functional~\eqref{eq:perturbedM} is continuous on this compact set.
By the Weierstrass theorem it attains its maximum.
Choose a function $v_\varepsilon$ at which this maximum is attained.
Let $v_0$ be an arbitrary normalized global extremal.
Then $v_0\in\mathcal G_n$ and $\{v_0\}_n=m_n$.
By the choice of $v_\varepsilon$ we obtain
\begin{equation}\label{eq:competitor}
 \re\{v_\varepsilon\}_n+\varepsilon t(v_\varepsilon)^2
 \geqslant
 m_n+\varepsilon t(v_0)^2.
\end{equation}
Moving the terms in~\eqref{eq:competitor} containing $\varepsilon$ to one side
and noting that $\re\{v_\varepsilon\}_n\leqslant m_n$, we obtain
\begin{equation}\label{choice}
 0\leqslant m_n-\re\{v_\varepsilon\}_n
 \leqslant\varepsilon\left(t(v_\varepsilon)^2-t(v_0)^2\right)\leqslant\varepsilon A^2.
\end{equation}
In particular, $\re\{v_\varepsilon\}_n>\frac{m_n}2$.

After combining terms with identical points and dropping zero terms we have
at least one term left since for a constant function $\{v\}_n=0$.
Using rotations that preserve the coefficient of order $n$ we arrange that $v_\varepsilon(0)>0$.

For a fixed number of remaining terms, small changes of all the parameters are admissible
by the strict inequality $\re\{v_\varepsilon\}_n>\frac{m_n}2$ and the continuity of the coefficient.
Since for $p(t)\coloneqq\varepsilon t^2$ we have $p''(t)=2\varepsilon>0$,
by Lemma~\ref{lem:strictPerturbation} all zeros of the function $Q$ corresponding to $v_\varepsilon$
are simple and lie on the circle.

Let $\varepsilon$ tend to zero along a sequence.
By compactness the sequence of normalized parameter tuples has a convergent subsequence.
Fix such a subsequence.
Let $f$ be the corresponding limit function.
By the choice of rotations, $v_\varepsilon(0)=e^{-t(v_\varepsilon)}\geqslant e^{-A}$.
Thus in the limit $f(0)\geqslant e^{-A}>0$.
Passing to the limit in~\eqref{choice}, we obtain $\re\{f\}_n=m_n$.
Since $f\in B$ and $|\{f\}_n|\leqslant m_n$, we have $\{f\}_n=m_n$.

It also follows from~\eqref{choice} that $t(v_\varepsilon)\geqslant t(v_0)$.
Passing to the limit, we obtain $t(f)\geqslant t(v_0)$ for each normalized global extremal $v_0$.
Since rotations preserve the parameter $t$, its value for $f$ is the largest among all global extremals.

By~\eqref{Q} the corresponding rational functions converge locally uniformly
in $\Delta$ even if some points $z_j$ coincide in the limit.
Since all these functions equal one at zero, by Hurwitz's theorem the limit function $Q$
has no zeros in $\Delta$.
After combining coincident points and dropping terms with zero parameters
we can apply Lemma~\ref{lem:symmetry} to the limit function.
Hence all zeros of $Q$ lie on $\partial\Delta$.
\end{proof}

\smallskip
By Theorem~\ref{th:extremalChoice} there exists a global extremal $f$ with the largest parameter $t$
for which $f(0)>0$, $\{f\}_n=m_n$ and all zeros of $Q$ lie on the circle.
Fix such a function $f$.
Thus all nonzero critical points of $G_n$ lie on $\partial\Delta$.

As a normalized global extremal, $f$ belongs to $\mathfrak E(n)$.
By Theorem~\ref{th:Stupin:localExtremalIsExtremalType} it belongs to $\mathbb E(n)$.

By~\eqref{atoms} the function $f$ satisfies
\begin{equation}\label{eq:rotatedAtoms}
 f=e^{-h},
 \qquad
 h(z)=\sum\limits_{j=1}^m\alpha_j K(z_j,z),
 \qquad
 1\leqslant m\leqslant n.
\end{equation}
Here $\alpha_j>0$, $z_j\coloneqq e^{i\varphi_j}$, $j=1,\ldots,m$, $0\leqslant\varphi_1<\ldots<\varphi_m<2\pi$.

\subsection{Passing to the upper half-plane}
Recall that in the equality case we expect to obtain $f(z)=F(-z^n,1)$.
In the argument of $F$ we want $e^{iu}$, so we set
\begin{equation}\label{eq:rotatedSubstitution}
 z\coloneqq e^{\frac{i(u+\pi)}n},
 \qquad
 -z^n=e^{iu}.
\end{equation}
Thus the change of variable incorporates a rotation through $\frac\pi n$.
The normalization of $f$ itself is preserved.

Set $T\coloneqq2\pi n$.
To each pole $\overline{z_j}$ of $h$ assign a number $x_j\in[0,T)$ by the condition
\begin{equation}\label{eq:rotatedPoles}
 e^{\frac{i(x_j+\pi)}n}=\overline{z_j}.
\end{equation}
Let us see how the substitution~\eqref{eq:rotatedSubstitution} transforms the level curve $|G_n(z)|=1$
and the critical points of $G_n$ on the unit circle.
Instead of circles centered at the origin we shall consider lines parallel to the real axis.
Introduce the meromorphic function
\begin{equation}\label{map}
 \Phi_n(u)\coloneqq u+\sum\limits_{j=1}^m\alpha_j\cot\frac{u-x_j}{2n}.
\end{equation}

For any function $f$ of the form~\eqref{eq:rotatedAtoms} extend $h$ meromorphically to the whole plane
and $f$ by the equality $f=e^{-h}$ away from the poles of $h$.
In~\eqref{Q} set $v\coloneqq f$.

\begin{Lemma}\label{lem:rotated}
Let $f$ have the form~\eqref{eq:rotatedAtoms}.
Then for $u$ away from the poles of $\Phi_n$ the substitution~\eqref{eq:rotatedSubstitution} gives the equalities
\begin{align}
 \label{eq:mapH}
 \Phi_n(u)&=u-ih(z),
 \qquad
 \Phi_n'(u)=Q(z),\\
 \label{exp}
 e^{i\Phi_n(u)}&=-G_n(z).
\end{align}
For the extremal $f$ chosen by Theorem~\ref{th:extremalChoice} the derivative $\Phi_n'$
has, on the real axis in each period $T$, exactly $2m$ zeros counted with multiplicity.
\end{Lemma}
\begin{proof}
Fix the function $f$ and the parameters in~\eqref{eq:rotatedAtoms}.
Set $\theta\coloneqq\frac{u-x_j}{2n}$.
From~\eqref{eq:rotatedSubstitution} and~\eqref{eq:rotatedPoles} we obtain
\[
 z_jz=e^{-\frac{i(x_j+\pi)}n}e^{\frac{i(u+\pi)}n}=e^{\frac{i(u-x_j)}n}=e^{2i\theta}.
\]
Hence
\[
 K(z_j,z)=\frac{1+e^{2i\theta}}{1-e^{2i\theta}}
 =
 \frac{e^{-i\theta}+e^{i\theta}}{e^{-i\theta}-e^{i\theta}}
 =
 i\cot\theta.
\]
Substituting the expression for the kernel into~\eqref{eq:rotatedAtoms} and comparing with~\eqref{map},
we obtain the first equality in~\eqref{eq:mapH}.
Differentiating the first equality in~\eqref{eq:mapH} with respect to $u$ and using~\eqref{Q}, we find
\[
 \Phi_n'(u)=1-ih'(z)\frac{iz}{n}=1+\frac{Dh(z)}n=Q(z).
\]
Finally, by~\eqref{eq:rotatedSubstitution}, \eqref{eq:mapH}, \eqref{eq:rotatedAtoms} and~\eqref{eq:defGn}
\[
 e^{i\Phi_n(u)}=e^{iu+h(z)}=-\frac{z^n}{f(z)}=-G_n(z).
\]

Let us now return to the chosen extremal $f$.
By Theorem~\ref{th:extremalChoice} all zeros of the corresponding function $Q$ lie on the circle.
By Lemma~\ref{lem:symmetry} there are exactly $2m$ of them counted with multiplicity.
As $u$ runs through the half-open interval $[0,T)$, the angle $\frac{u+\pi}{n}$ increases by $2\pi$,
so that $z$ traverses the circle exactly once.
The substitution~\eqref{eq:rotatedSubstitution} preserves the multiplicities of the zeros since
$\frac{dz}{du}=\frac{iz}{n}\ne0$.
Hence on the real axis $\Phi_n'$ has $2m$ zeros per period counted with multiplicity.
\end{proof}

\smallskip
Simple zeros may have coalesced in the limit.
How can we tell how many zeros remain between two adjacent poles?

\begin{Lemma}\label{lem:betweenPoles}
Let $f$ have the form~\eqref{eq:rotatedAtoms} and suppose that in each period $T$ on the real axis
$\Phi_n'$ has exactly $2m$ zeros counted with multiplicity.
Then between any two adjacent poles of $\Phi_n$ the derivative $\Phi_n'$ is strictly concave
and has either two simple zeros or one double zero.
In particular, its maximum on each such interval is nonnegative.
\end{Lemma}
\begin{proof}
Fix an interval between adjacent poles.
Differentiating~\eqref{map}, we obtain
\[
 \Phi_n'(x)=1-\frac1{2n}\sum\limits_{j=1}^m
 \frac{\alpha_j}{\sin^2\frac{x-x_j}{2n}}.
\]
At the endpoints of the interval $\Phi_n'$ tends to $-\infty$.
Since for $\sin y\ne0$
\[
 \frac{d^2}{dy^2}\frac1{\sin^2 y}
 =
 \frac2{\sin^2 y}+\frac{6\cos^2 y}{\sin^4 y}>0,
\]
we have $\Phi_n'''(x)<0$.
By Rolle's theorem the interval contains at most two zeros of $\Phi_n'$ counted with multiplicity.
There are exactly $m$ intervals per period.
By hypothesis there are $2m$ zeros in all, so each interval contains exactly two counted with multiplicity.
If they coincide the maximum is zero, otherwise it is positive.
\end{proof}

\section{Two integral identities}

We return to the problem of choosing a contour of integration posed in \S\,\ref{sec:extremalChoice}.
By Lemma~\ref{lem:rotated}, under the substitution~\eqref{eq:rotatedSubstitution} the critical points of $G_n$
on the unit circle correspond to the real zeros of $\Phi_n'$.
Let us determine the endpoints of the arcs discussed in \S\,\ref{sec:extremalChoice}.

Between two adjacent poles, $\Phi_n$ decreases near each of them.
We replace the decreasing portions on either side of each pole by a single arc in the upper half-plane
along which $\Phi_n$ takes increasing real values.
Thus between adjacent poles we must find the end of one arc and the beginning of the next.
By Lemma~\ref{lem:betweenPoles} each interval contains exactly two zeros of $\Phi_n'$ counted with multiplicity.
We show that these are precisely the desired endpoints.

The construction of such a curve is given in~\cite[parts~3.1--3.3]{Mira} and~\cite[\S\,2.2]{Zhang}.
We shall need both the arcs themselves and their projections onto the real axis.
We therefore study the graph and its mapping onto the line separately
(Lemmas~\ref{lem:graph} and~\ref{lem:boundary}).
We give the argument for any function $f$ of the form~\eqref{eq:rotatedAtoms} for which
$\Phi_n'$ has, in each period $T$, exactly $2m$ real zeros counted with multiplicity.
In particular, by Lemma~\ref{lem:rotated} the argument applies to the chosen extremal.

\subsection{Height of an arc above the real axis}
Let us examine the geometric meaning of the substitution~\eqref{eq:rotatedSubstitution}.
Let $u=x+iy$.
Then
\[
 \arg z=\frac{x+\pi}n\pmod{2\pi},
 \qquad
 |z|=e^{-\frac yn}.
\]
Fix $x$ and let $y$ increase from zero to infinity.
The point $z$ moves along a radius from the circle to the origin.
In particular, the vertical ray $x=x_j$, $y\geqslant0$ maps onto the radius
starting at the pole $\overline{z_j}$ of $h$, with its endpoint $z=0$ removed.

Which point on each radius should we take to construct the contour?
By~\eqref{exp} away from the poles of $\Phi_n$
\[
 |G_n(z)|=e^{-\im\Phi_n(x+iy)}.
\]
Thus we must find the height $y$ at which $\im\Phi_n(x+iy)=0$.
On the real axis this condition holds everywhere except at the poles.
To bypass the poles we seek a solution with $y>0$.
If one exists, we choose it.
Otherwise we retain the point on the circle.
Under the substitution~\eqref{eq:rotatedSubstitution} a single traversal of the unit circle corresponds to
a segment of the real axis of length $T$ with its endpoints identified.

For $u=x+iy$, $y>0$ write the partial fraction expansion of the cotangent in the form
\begin{equation}\label{eq:cotSymmetric}
 \cot\frac{u-x_j}{2n}
 =
 \lim\limits_{N\to\infty}\sum\limits_{k=-N}^N\frac{2n}{u-x_j-kT}.
\end{equation}
Since
\[
 \im\frac{2n}{u-x_j-kT}=-\frac{2ny}{(x-x_j-kT)^2+y^2},
\]
substituting~\eqref{eq:cotSymmetric} into~\eqref{map} and taking imaginary parts, we obtain
\begin{equation}\label{height}
 D_0(x,y)\coloneqq1-\frac{\im\Phi_n(x+iy)}y
 =
 \sum\limits_{j=1}^m\sum\limits_{k\in\mathbb Z}
 \frac{2n\alpha_j}{(x-x_j-kT)^2+y^2}.
\end{equation}
Away from the poles the series in~\eqref{height} and the series of its partial derivatives converge locally uniformly.
Indeed, on each compact set their terms as $|k|\to\infty$ are $O(|k|^{-2})$.
Differentiating~\eqref{height} with respect to $y$, we find
\begin{equation}\label{eq:heightY}
 (D_0)_y(x,y)
 =
 -\sum\limits_{j=1}^m\sum\limits_{k\in\mathbb Z}
 \frac{4n\alpha_j y}{((x-x_j-kT)^2+y^2)^2}<0,
 \qquad
 y>0.
\end{equation}
Thus for each fixed $x\in\R$ the function $D_0(x,y)$ is strictly decreasing in $y$ on $(0,+\infty)$.
For $y=0$ set $D_0(x,0)\coloneqq1-\Phi_n'(x)$ away from the poles and $D_0(x,0)\coloneqq+\infty$ at the poles.

Define $w(x)$ as the positive solution of $D_0(x,w(x))=1$ if $D_0(x,0)>1$
and set $w(x)\coloneqq0$ otherwise.

By an \emph{arc} we mean the part of the graph of $u=x+iw(x)$ above a component $(a,b)$ of the set $\{x:w(x)>0\}$.
Its \emph{base} is the interval $(a,b)$.

\begin{Lemma}\label{lem:graph}
The function $w$ is uniquely defined, continuous, periodic with period $T$ and smooth on the bases of the arcs.
Each base contains exactly one pole of $\Phi_n$.
At the other points of the base $\Phi_n'<0$.
The endpoints of the arcs coincide with the zeros of $\Phi_n'$ on the line.
Each such zero is simple or double.
\end{Lemma}

\begin{proof}
Fix a function $\Phi_n$ of the form~\eqref{map} whose derivative has on the real axis
in each period $T$ exactly $2m$ zeros counted with multiplicity.
By~\eqref{height} for $y>0$ the function $D_0$ is jointly continuous in $x$ and $y$.
Fix $x\in\R$.
Away from the poles $\Phi_n(x)$ and $\Phi_n'(x)$ are real, so as $y\to0+$
\[
 \frac{\im\Phi_n(x+iy)}y
 =
 \im\frac{\Phi_n(x+iy)-\Phi_n(x)}y
 \longrightarrow
 \im(i\Phi_n'(x))=\Phi_n'(x).
\]
At a pole $x=x_j+kT$ one term of the series in~\eqref{height} equals $\frac{2n\alpha_j}{y^2}$.
Thus in either case $D_0(x,y)\to D_0(x,0)$.
For $D_0(x,0)\leqslant1$, since $D_0(x,y)$ is strictly decreasing in $y$,
the equation $D_0(x,y)=1$ has no positive solutions.
As $y\to+\infty$ the cotangents in~\eqref{map} tend to $-i$.
Hence by~\eqref{height} we obtain $D_0(x,y)\to0$.
Consequently, for $D_0(x,0)>1$ a positive solution exists and is unique.
It follows from~\eqref{height} and the definition of $w$ that $w$ has period $T$.

At every point where $w(x)>0$ the function $w$ is smooth by the implicit function theorem since $(D_0)_y(x,w(x))<0$.

Now let $w(x_0)=0$.
Fix $\varepsilon>0$.
Since $D_0(x_0,y)$ is strictly decreasing in $y$, we obtain $D_0(x_0,\varepsilon)<D_0(x_0,0)\leqslant1$.
By continuity, $D_0(x,\varepsilon)<1$ in some neighborhood of $x_0$.
In this neighborhood the definition of $w$ and strict decrease of $D_0(x,y)$ in $y$ give $0\leqslant w(x)<\varepsilon$.
Hence $w$ is continuous at $x_0$.

It remains to find the bases of the arcs.
Between adjacent poles the equation $D_0(x,0)=1$ is equivalent to $\Phi_n'(x)=0$.
By Lemma~\ref{lem:betweenPoles} it has either two simple roots or one double root.
Between two distinct roots strict concavity gives $\Phi_n'(x)>0$,
so that $D_0(x,0)<1$ and $w(x)=0$.

Consider the two open intervals from an arbitrary pole to the nearest roots to its left and right.
On both intervals $D_0(x,0)>1$.
By the definition of $w$ we have $w(x)>0$ there.
By the definition of $D_0(x,0)$ we have $\Phi_n'(x)<0$ there.
At the pole itself $w(x)>0$, while at the roots $w(x)=0$.
Hence these two intervals together with the pole form the base of a single arc.
At a double root two adjacent arcs share an endpoint.
\end{proof}

\smallskip
Set $\chi(x)\coloneqq\Phi_n(x+iw(x))$.

\begin{Lemma}\label{lem:boundary}
The function $\chi$ is continuous and strictly increasing on $\R$.
It maps $\R$ onto $\R$ and satisfies $\chi(x+T)=\chi(x)+T$.
Away from the endpoints of the arcs $\re\Phi_n'(x+iw(x))>0$.
\end{Lemma}

\begin{proof}
Fix a function $\Phi_n$ of the form~\eqref{map} whose derivative has on the real axis
in each period $T$ exactly $2m$ zeros counted with multiplicity.
For $w(x)>0$ the value $\chi(x)$ is real by~\eqref{height}.
For $w(x)=0$ the reality of $\chi(x)$ follows from~\eqref{map}.
Continuity of $\chi$ follows from Lemma~\ref{lem:graph} since the graph contains no poles.

On the base of an arc set $u\coloneqq x+iw(x)$.
By~\eqref{height} $\im\Phi_n(x+iy)=y(1-D_0(x,y))$.
Hence by the Cauchy--Riemann equations, the equality $D_0(x,w(x))=1$ and~\eqref{eq:heightY}
\begin{equation}\label{eq:realDerivativeArc}
 \re\Phi_n'(u)
 =
 \left.\frac{\partial}{\partial y}\im\Phi_n(x+iy)\right|_{y=w(x)}
 =
 -w(x)(D_0)_y(x,w(x))>0.
\end{equation}
How can we determine the sign of $\chi'(x)$ without evaluating $w'(x)$?
By the definition of $\chi$ and the chain rule,
\[
 \frac{\chi'(x)}{\Phi_n'(u)}=1+iw'(x).
\]
Take real parts.
Since $\chi'(x)$ is real,
\[
 \chi'(x)\frac{\re\Phi_n'(u)}{|\Phi_n'(u)|^2}=1.
\]
Hence by~\eqref{eq:realDerivativeArc} on the base of the arc $\chi'(x)>0$.

For $D_0(x,0)<1$ the function $w$ vanishes in a neighborhood of $x$.
Thus
\[
 \chi'(x)=\Phi_n'(x)=1-D_0(x,0)>0.
\]

By Lemma~\ref{lem:graph} only finitely many endpoints of arcs remain in each period.
Thus by continuity $\chi$ is strictly increasing on $\R$.

By~\eqref{map} $\Phi_n(u+T)=\Phi_n(u)+T$.
Periodicity of $w$ gives $\chi(x+T)=\chi(x)+T$.
Hence by continuity $\chi(\R)=\R$.
\end{proof}

\subsection{The contour of integration in the unit disk}
Denote by $\Omega_w$ the domain $y>w(x)$ and by $\HH$ the upper half-plane.

We can now see what the domain $\Omega_w$ looks like in the $z$-plane.
Denote by $\gamma$ the image of the graph of $u=x+iw(x)$ under the substitution~\eqref{eq:rotatedSubstitution}.
Substituting $u\coloneqq x+iw(x)$ into~\eqref{exp}, we obtain
\begin{equation}\label{eq:levelContour}
 z(x)\coloneqq e^{-\frac{w(x)}{n}}e^{\frac{i(x+\pi)}n},
 \qquad
 G_n(z(x))=-e^{i\chi(x)}.
\end{equation}
Since $w$ is continuous with period $T\coloneqq2\pi n$, in one period the point $z(x)$ traces
a simple closed curve in the positive direction.
Each ray from the origin meets $\gamma$ at exactly one point.
For fixed $x$ the points above the graph map to points on the same radius closer to zero.
Thus the image of the domain $\Omega_w$ is $D_\gamma\setminus\{0\}$, where $D_\gamma$ is starlike with respect to zero.

For $w(x)=0$ the point $z(x)$ lies on the unit circle.
Over each base the curve $\gamma$ enters the disk.
Since $w(x_j)>0$, all poles $\overline{z_j}$ of $h$ remain outside $\overline{D_\gamma}$.
Hence $f=e^{-h}$ is holomorphic in $\overline{D_\gamma}$ and does not vanish there.
It follows from~\eqref{eq:levelContour} that $|G_n|=1$ on $\gamma$.
To apply Lemma~\ref{lem:contourCoefficient} it remains to verify the rectifiability of $\gamma$.
For this we consider the behavior of the graph near the endpoints of each arc.

\begin{center}
\begin{tikzpicture}[font=\small,>=stealth]
 \begin{scope}[x=1.05cm,y=1.45cm]
  \def\duga{(-1.571,0) .. controls (-1.571,.865) and (-.862,1.543) .. (0,1.543)
           .. controls (.862,1.543) and (1.571,.865) .. (1.571,0)}
  \fill[blue!8] (-3.142,0) -- \duga -- (3.142,0) -- (3.142,2.25) -- (-3.142,2.25) -- cycle;
  \draw[->] (-3.4,0) -- (3.5,0) node[right] {$x$};
  \draw[->] (0,-.08) -- (0,2.46) node[above] {$y$};
  \draw[very thick,blue!55!black] (-3.142,0) -- \duga -- (3.142,0);
  \draw[densely dashed] (-3.142,0) -- (-3.142,2.25) (3.142,0) -- (3.142,2.25);
  \node at (-2.05,1.76) {$\Omega_w$};
  \node[above right] at (.7,1.39) {$y=w(x)$};
  \draw[->,thick,red!75!black] (0,1.57) -- (0,2.12);
  \fill (0,1.543) circle (1.3pt) node[above left] {$A$};
  \fill[white] (0,0) circle (1.9pt);
  \draw (0,0) circle (1.9pt) node[below=2pt] {$0$};
  \node[below=2pt] at (-3.142,0) {$-\pi$};
  \node[below=2pt] at (3.142,0) {$\pi$};
  \node[below=2pt] at (-1.571,0) {$-\frac\pi2$};
  \node[below=2pt] at (1.571,0) {$\frac\pi2$};
 \end{scope}
 \draw[->] (4.05,1.57) -- (5.55,1.57) node[midway,above] {$z\coloneqq -e^{iu}$};
 \begin{scope}[shift={(8.1cm,1.57cm)},scale=1.81]
  \begin{scope}[rotate=180]
  \def\kontur{(0,1) arc (90:270:1)
    .. controls (0,-.72) and (.078,-.504) .. (.15,-.302)
    .. controls (.19,-.19) and (.214,-.089) .. (.214,0)
    .. controls (.214,.089) and (.19,.19) .. (.15,.302)
    .. controls (.078,.504) and (0,.72) .. (0,1)}
  \fill[blue!8] \kontur;
  \draw[densely dashed] (0,-1) arc (-90:90:1);
  \draw[very thick,blue!55!black] \kontur;
  \end{scope}
  \draw[->] (-1.13,0) -- (1.27,0) node[right] {$\re z$};
  \draw[->] (0,-1.13) -- (0,1.25) node[above] {$\im z$};
  \node[above right] at (0,1) {$i$};
  \node[below right] at (0,-1) {$-i$};
  \draw[->,thick,red!75!black] (-.208,0)--(-.05,0);
  \fill (-.214,0) circle (.74pt) node[above left] {$-e^{iA}$};
  \fill[white] (-1,0) circle (1.08pt);
  \draw (-1,0) circle (1.08pt) node[below left] {$-1$};
  \node[below right] at (0,0) {$0$};
 \end{scope}
\end{tikzpicture}

{\small One period for $n=m=1$, $x_1=0$, $\alpha_1=1$.
The point $A\coloneqq iw(0)$ corresponds to the point $-e^{-w(0)}$ on the negative real axis.
Open circles indicate the poles $\Phi_1$ and $h$.}
\end{center}

In the case shown $\Phi_1(u)=u+\cot\frac u2$.
Its derivative $\frac{\cos u}{\cos u-1}$ vanishes on $[-\pi,\pi]$ at the points
$-\frac{\pi}{2}$ and $\frac{\pi}{2}$.
By Lemma~\ref{lem:graph} these points are the endpoints of the arc.

Along the arc the real value of $\Phi_1$ increases from $-1-\frac{\pi}{2}$ to $1+\frac{\pi}{2}$.
On the left half of the base it decreases from $-1-\frac{\pi}{2}$ to $-\infty$,
and on the right half from $+\infty$ to $1+\frac{\pi}{2}$.
Thus the arc corresponds to an interval and its base with the pole removed to two open rays.
The closures of these rays will serve as the slits in the Dirichlet problem.

\begin{Lemma}\label{lem:smoothArc}
Each arc is piecewise smooth up to its endpoints.
The contour $\gamma$ defined by~\eqref{eq:levelContour} is rectifiable.
\end{Lemma}
\begin{proof}
Fix an arc.
In the interior of its base this follows from Lemma~\ref{lem:graph}.

Let $p$ be one of its endpoints.
By Lemma~\ref{lem:graph} the point $p$ is a simple or double zero of $\Phi_n'$.
Hence in a neighborhood of $p$ we can write
\[
 \Phi_n(u)-\Phi_n(p)=\varphi(u)^j,
 \qquad
 j\in\{2,3\},
 \qquad
 \varphi(p)=0,
 \qquad
 \varphi'(p)\ne0.
\]
Indeed, it suffices to factor out $(u-p)^j$ and take a root of order $j$
of the remaining nonvanishing holomorphic factor.
Since $\Phi_n$ is real on the arc, in the coordinate $\varphi$ the arc near $p$ lies on one
of the rays with arguments $\frac{\pi k}j$, $k=0,\ldots,2j-1$.
The inverse map is conformal at zero.
This gives the required smoothness.

In each period the graph consists of finitely many such arcs and segments.
Under the substitution~\eqref{eq:rotatedSubstitution} their images are piecewise smooth.
Hence the contour $\gamma$ is rectifiable.
\end{proof}

\subsection{Mapping the interior of the contour onto the disk}

As we traverse $\gamma$, the argument of $G_n$ by~\eqref{eq:levelContour} and Lemma~\ref{lem:boundary}
increases by $2\pi n$.
For the point on the circle to make one turn, take the $n$th root of $G_n$.
We generalize Zhang's argument for a single arc per period
(see~\cite[\S\,3.1, start of the proof of Lemma~3.1 up to formula~(3.5)]{Zhang}).

Consider the function
\begin{equation}\label{eq:rootMap}
 G(z)\coloneqq z\exp\left(\frac{h(z)}n\right).
\end{equation}

\begin{Assertion}\label{st:rootDisk}
The function $G$ maps the domain $D_\gamma$ conformally onto $\Delta$ and maps
$\overline{D_\gamma}$ one-to-one onto $\overline\Delta$.
Under the substitution~\eqref{eq:rotatedSubstitution} away from the poles of $\Phi_n$ we have
\begin{equation}\label{eq:rotatedRoot}
 G(z)=e^{\frac{i(\Phi_n(u)+\pi)}n}.
\end{equation}
\end{Assertion}
\begin{proof}
Fix a function $f$ of the form~\eqref{eq:rotatedAtoms} satisfying the hypotheses of Lemma~\ref{lem:betweenPoles}.
Since all poles of $h$ lie outside $\overline{D_\gamma}$, by~\eqref{eq:rootMap}
the function $G$ is holomorphic in $\overline{D_\gamma}$ and $G^n=G_n$.
By~\eqref{eq:rotatedSubstitution}, \eqref{eq:rootMap} and~\eqref{eq:mapH} we obtain
\[
 G(z)=e^{\frac{i(u+\pi)}n}e^{\frac{h(z)}n}=e^{\frac{i(\Phi_n(u)+\pi)}n}.
\]
In particular, for $u=x+iw(x)$ relation~\eqref{eq:rotatedRoot} gives $G(z(x))=e^{\frac{i(\chi(x)+\pi)}n}$.
By Lemma~\ref{lem:boundary} the function $\chi$ is strictly increasing and $\chi(x+T)=\chi(x)+T$.
Thus $G$ maps $\gamma$ one-to-one onto $\partial\Delta$ preserving orientation.
By the maximum modulus principle, $|G|<1$ in $D_\gamma$.
By the argument principle each value in $\Delta$ is taken exactly once counting multiplicity.
Hence $G$ maps $D_\gamma$ conformally onto $\Delta$.
The inverse function is continuous in $\overline\Delta$ since $G$ is continuous and injective
on the compact set $\overline{D_\gamma}$.

\end{proof}

\subsection{One contour for all harmonics}

Recall that $T\coloneqq2\pi n$.
Let $J$ be a segment of length $T$ whose left endpoint is an endpoint of an arc.

By the \emph{image of the arc} over $(a,b)$ we mean the interval $I\coloneqq(\chi(a),\chi(b))$.

\smallskip
Now by Lemma~\ref{lem:contourCoefficient} we can express $\re\{f\}_n$
as an integral of $\cos\chi(x)$ over $J$.
Why go beyond evaluating this integral?
To obtain a sharp bound we shall add to it an expression that vanishes by
the integral identity~\eqref{balance}.
This identity involves an arbitrary continuous real $T$-periodic function $W$.
By choosing it suitably we can make the integrand in~\eqref{key}
nonnegative at every point.

We use two integral identities of Zhang~\cite[\S\,2.3, Lemma~2.1]{Zhang}.
We write the first (formula~(2.15)) as~\eqref{twomeans}
and the second (formula~(2.16)) for a single base as~\eqref{eq:baseIdentity}.
For the first identity it suffices to consider the harmonics of period $T$.
We show that the same contour of integration works for all harmonics.

\smallskip
Fix $k\in\mathbb N$.
In Lemma~\ref{lem:contourCoefficient}, replacing $n$ by $k$, we want to replace $G_n$ by $G^k$.
Which function should replace $f$?
From the equality $\frac{z^k}{f_k(z)}=G(z)^k$ and~\eqref{eq:rootMap} we find
\begin{equation}\label{eq:harmonicFunction}
 f_k(z)\coloneqq\exp\left(-\frac kn h(z)\right).
\end{equation}
In particular, $f_n=f$.

\begin{Lemma}\label{lem:harmonics}
For every positive integer $k$ the following equalities hold
\begin{equation}\label{eq:negativeHarmonic}
 2\int\limits_J e^{-\frac{ik}n\chi(x)}\,dx
 =
 T e^{\frac{ik\pi}n}\{f_k\}_k
 =
 \int\limits_J e^{-\frac{ik}n\Phi_n(x)}\,dx.
\end{equation}
The values of the integrand at the poles of $\Phi_n$ may be chosen arbitrarily.
\end{Lemma}
\begin{proof}
Fix $k\in\mathbb N$.
By~\eqref{eq:harmonicFunction} the function $f_k$ is holomorphic in $\overline{D_\gamma}$
and does not vanish there.
By Lemma~\ref{lem:smoothArc} the contour $\gamma$ is rectifiable.
By~\eqref{eq:levelContour} and~\eqref{eq:rotatedRoot} on this contour
\[
 G(z(x))^k=e^{\frac{ik}n(\chi(x)+\pi)},
 \qquad
 d\arg z=\frac{dx}n.
\]
Hence by Lemma~\ref{lem:contourCoefficient}
\[
 \{f_k\}_k=\frac1{\pi n}\int\limits_J e^{-\frac{ik}n(\chi(x)+\pi)}\,dx.
\]

Compute the same coefficient on the circle of radius $r$, $0<r<1$.
By the Cauchy formula,
\[
 r^k\{f_k\}_k=\frac1T\int\limits_J
 f_k\left(re^{\frac{i(x+\pi)}n}\right)e^{-\frac{ik}n(x+\pi)}\,dx.
\]
Away from the poles of $\Phi_n$, as $r\to1-$ the integrand by~\eqref{eq:rotatedRoot}
tends to $e^{-\frac{ik}n(\Phi_n(x)+\pi)}$.
Since $|f_k|\leqslant1$ in $\Delta$, Lebesgue's dominated convergence theorem allows passage to the limit under the
integral sign.
Multiplying both expressions for the coefficient by $Te^{\frac{ik\pi}n}$, we obtain~\eqref{eq:negativeHarmonic}.
\end{proof}

\begin{Lemma}\label{lem:twomeans}
For every continuous real $T$-periodic function $W$ the following identity holds
\begin{equation}\label{twomeans}
 2\int\limits_J W(\chi(x))\,dx
 =
 \int\limits_J W(q)\,dq+\int\limits_J W(\Phi_n(x))\,dx.
\end{equation}
Moreover,
\begin{equation}\label{moment}
 2\int\limits_J\cos\chi(x)\,dx=-T\re\{f\}_n.
\end{equation}
\end{Lemma}

\begin{proof}
Fix a function $W$ as in the lemma.
For $k=n$ we have $f_n=f$ and $e^{\frac{ik\pi}n}=-1$.
Taking real parts in the first equality of~\eqref{eq:negativeHarmonic} gives~\eqref{moment}.

Taking real and imaginary parts for each $k\in\mathbb N$ in~\eqref{eq:negativeHarmonic},
we obtain~\eqref{twomeans} for all nonconstant harmonics
since their means over a period vanish.
For a constant function the identity is obvious.
By the Weierstrass theorem choose trigonometric polynomials $W_j$ of period $T$
converging uniformly to $W$ on the line.
Replacing $W$ by $W_j$ changes each of the three integrals in~\eqref{twomeans}
by at most $T\|W-W_j\|_\infty$.
Hence in the identity~\eqref{twomeans} for $W_j$ we can pass to the limit as $j\to\infty$.
\end{proof}

\subsection{The Dirichlet problem in the plane with two slits}
In~\eqref{twomeans} the argument $\chi(x)$ on the left increases, while in the last integral on the right
the argument $\Phi_n(x)$ has a discontinuity on each base.
Let us replace $\Phi_n(x)$ by $\chi(x)$ there too.
To do so we must change the values of $W$ on the images of the arcs.
Let us see how the two slits arise.
Let the arc above $(a,b)$ have image $I\coloneqq(l,r)$ and let $p$ be the pole of $\Phi_n$ on its base.
By Lemmas~\ref{lem:graph} and~\ref{lem:boundary} along the arc the values of $\Phi_n$ increase from $l$ to $r$.
On the base, by Lemma~\ref{lem:graph} the function $\Phi_n$ decreases on both sides of $p$.
Since the residue at $p$ is positive by~\eqref{map}, we obtain
\[
 \Phi_n((a,p))=(-\infty,l),
 \qquad
 \Phi_n((p,b))=(r,+\infty).
\]
Thus to transfer the integral from the base to the arc we must use the values of $W$
on two rays to obtain the values of a new function on the interval between them.
We solve this problem by harmonic extension (Assertion~\ref{st:balance}).

\smallskip
Fix real numbers $l<r$ and set $I\coloneqq(l,r)$.

Denote by $\Omega_I$ the plane
slit along the rays $(-\infty,l]$ and $[r,+\infty)$.

For $x\in I$ set $W_I(x)\coloneqq\sqrt{(x-l)(r-x)}$.

For a continuous bounded real function $W$ on the line denote by $\av_I W$
the bounded harmonic function in $\Omega_I$ with boundary values $W$ on both banks of the slits.
On the slits themselves set $\av_I W\coloneqq W$.

Following Zhang~\cite[\S\,2.3, formulas~(2.12), (2.13)]{Zhang}, we derive from the Poisson formula
the integral representation~\eqref{poisson} used by Mira to define the mean on an interval
in~\cite[\S\,4.2, formula~(12)]{Mira}.
For the comparison below we need the explicit form and positivity of the kernel.
Introduce the functions
\begin{equation}\label{eq:slitMap}
 s(q)\coloneqq\sqrt{\frac{q-l}{r-q}},
 \qquad
 \re s(q)>0,
 \qquad
 \varphi(q)\coloneqq\frac{s(q)-1}{s(q)+1}.
\end{equation}

\begin{Assertion}\label{st:poisson}
For every continuous bounded real function $W$ on the line the extension $\av_I W$
exists, is unique and is continuous at the endpoints of the interval.
For $x\in I$ we have the formula
\begin{equation}\label{poisson}
 \av_I W(x)=\frac{W_I(x)}{\pi}\int\limits_{\R\setminus[l,r]}
 \frac{W(t)\,dt}{|t-x|\sqrt{(t-l)(t-r)}}.
\end{equation}
The kernel in~\eqref{poisson} is positive and integrates to one.
\end{Assertion}

\begin{proof}
Take $W$ as in the assertion.

The function $s$ in~\eqref{eq:slitMap} maps $\Omega_I$ conformally onto the right half-plane,
and $\varphi$ maps $\Omega_I$ onto the disk.
Existence and uniqueness follow from the Poisson formula in the disk.
The two points of the circle corresponding to infinity do not affect the Poisson integral.
Continuity at the endpoints follows from continuity of the boundary data.

Fix $x\in I$.
In the Poisson formula for the right half-plane at $s(x)$ the kernel at the point $iy$ of the imaginary axis equals
$\frac{s(x)}{\pi(s(x)^2+y^2)}$.
By~\eqref{eq:slitMap} the points $\pm iy$ for $y>0$, $y\ne1$ correspond to the two banks of the same slit
at the point $t$, where $y^2=\frac{t-l}{t-r}$.
For $0<y<1$ we obtain $t<l$ and for $y>1$ we obtain $t>r$.
Since the boundary values on both banks equal $W(t)$, we combine the integrals over the two halves of the imaginary axis
and change variables from $y$ to $t$.
Since
\[
 \left|\frac{dy}{dt}\right|=\frac{r-l}{2y(t-r)^2},
 \qquad
 s(x)^2+y^2=\frac{(r-l)(t-x)}{(r-x)(t-r)},
\]
we have
\[
 \frac{2s(x)}{\pi(s(x)^2+y^2)}\left|\frac{dy}{dt}\right|
 =
 \frac{s(x)(r-x)}{\pi|t-x|y|t-r|}
 =
 \frac{W_I(x)}{\pi|t-x|\sqrt{(t-l)(t-r)}}.
\]
This gives~\eqref{poisson}.

The form of the kernel in~\eqref{poisson} shows that it is positive.
Setting in~\eqref{poisson} the function $W\equiv1$ and noting that $\av_I1\equiv1$, we see that the kernel integrates to
one.
\end{proof}

\subsection{The second integral identity}
For a continuous real $T$-periodic function $W$ define a function $\mathcal PW$ on the line.
On each arc image $I$ set $\mathcal PW\coloneqq\av_I W$, and outside these intervals set
$\mathcal PW\coloneqq W$.

\begin{Lemma}\label{lem:operator}
For every continuous real $T$-periodic function $W$ the function $\mathcal PW$
is continuous, has period $T$ and satisfies $\|\mathcal PW\|_\infty\leqslant\|W\|_\infty$.
\end{Lemma}

\begin{proof}
Fix a continuous real $T$-periodic function $W$.

By Lemmas~\ref{lem:graph} and~\ref{lem:boundary} each segment contains only finitely many images of arc endpoints.
By Assertion~\ref{st:poisson} the extension agrees with $W$ at the endpoints of each interval.
Hence $\mathcal PW$ is continuous.

By Lemma~\ref{lem:boundary} we have $\chi(x+T)=\chi(x)+T$.
Thus by periodicity of $w$ translation by $T$ takes arc images to arc images.
By uniqueness of harmonic extension $\mathcal PW$ has the same period $T$ as $W$.

The positivity of the kernel in~\eqref{poisson} and the fact that its integral equals one
give the estimate
\[
 \|\mathcal PW\|_\infty\leqslant\|W\|_\infty.
\]
\end{proof}

\smallskip
In~\cite[\S\,4.2, Proposition~6]{Mira} an identity analogous to~\eqref{balance}
is written in terms of the derivative of the inverse function.
We retain the variable $x$ of integration in Lemma~\ref{lem:twomeans}.
For this it suffices to transfer the integral on each base from the segment to the arc.
Denote by $\Gamma_{a,b}$ the arc over $(a,b)$ oriented from left to right.
Which part of the boundary corresponds to the Dirichlet data?

\begin{center}
\begin{tikzpicture}[x=1.05cm,y=1cm,>=stealth,font=\small]
 \fill[blue!6] (0,0) arc (180:0:1.75) -- cycle;
 \draw[->] (-.45,0)--(4,0) node[right] {$x$};
 \draw[very thick,blue!65!black] (0,0) arc (180:0:1.75);
 \draw[->,thick,blue!65!black] (1.57,1.741) arc (96:84:1.75);
 \draw[very thick,red!65!black] (0,0)--(1.69,0) (1.81,0)--(3.5,0);
 \draw[fill=white] (1.75,0) circle (1.8pt) node[below] {$p$};
 \node[below] at (0,0) {$a$};
 \node[below] at (3.5,0) {$b$};
 \node[above] at (1.75,1.75) {$\Gamma_{a,b}$};
 \draw[->] (4.45,1)--(5.85,1) node[midway,above] {$\Phi_n$};
 \draw[->] (6.2,0)--(11.9,0) node[right] {$q$};
 \draw[very thick,red!65!black] (6.4,0)--(7.9,0) (10.1,0)--(11.6,0);
 \draw[very thick,blue!65!black] (7.9,0)--(10.1,0);
 \draw[->,thick,blue!65!black] (8.85,0)--(9.15,0);
 \draw[->,thick,red!65!black] (7.25,0)--(6.95,0) (11.05,0)--(10.75,0);
 \fill (7.9,0) circle (1.35pt) node[below] {$l$};
 \fill (10.1,0) circle (1.35pt) node[below] {$r$};
 \node[above] at (9,0) {$I$};
\end{tikzpicture}\par\nopagebreak
{\small The arc maps to the interval $I$ and the parts of its base on either side of the pole $p$ to two rays.
As we move along the base from left to right, the value of $\Phi_n$ decreases on each ray.}
\end{center}

To transfer the integral we need the following consequence of Cauchy's theorem.

\begin{Lemma}\label{lem:transfer}
For every bounded function $C$ holomorphic in the lower half-plane
and continuous up to the real axis we have
\begin{equation}\label{transfer}
 \int\limits_{\Gamma_{a,b}} C(\Phi_n(u))\,du=\int\limits_a^b C(\Phi_n(x))\,dx.
\end{equation}
\end{Lemma}
\begin{proof}
Fix the arc $\Gamma_{a,b}$ and a function $C$ as in the lemma.
By Lemma~\ref{lem:smoothArc} the arc is piecewise smooth up to its endpoints.
By Lemma~\ref{lem:graph} the base of the arc contains exactly one pole $\Phi_n$.
We interpret the integral on the right of~\eqref{transfer} as improper at this pole.
It converges absolutely since $C$ is bounded.

Below the arc $\Gamma_{a,b}$ we have $\im\Phi_n<0$ by~\eqref{height}
and the strict decrease of $D_0(x,y)$ in $y>0$.
Excise a small half-disk centered at the pole.
By Cauchy's theorem the integral of $C\circ\Phi_n$ around the boundary of the remaining domain vanishes.
The contributions of the indentation and the removed segment tend to zero since $C$ is bounded.
Letting the radius of the half-disk tend to zero gives~\eqref{transfer}.
\end{proof}

\smallskip
How can we use Lemma~\ref{lem:transfer} when only a real function $W$ is given?
Take a holomorphic function whose real part solves the Dirichlet problem.
To avoid requiring the harmonic conjugate to be bounded, first contract the disk
onto which the domain $\Omega_I$ maps toward its center.

\begin{Lemma}\label{lem:singleArc}
Let $(a,b)$ be the base of an arc with image $I$.
For each bounded continuous real function $W$ on the line
\begin{equation}\label{eq:baseIdentity}
 \int\limits_a^b W(\Phi_n(x))\,dx=\int\limits_a^b \av_I W(\chi(x))\,dx.
\end{equation}
\end{Lemma}
\begin{proof}
Fix a function $W$ and the arc $\Gamma_{a,b}$ over $(a,b)$ with image $I\coloneqq(l,r)$.
By Lemma~\ref{lem:graph} on the base on either side of the pole $\Phi_n'<0$.
Since $\Phi_n(a)=l$ and $\Phi_n(b)=r$, we have $\Phi_n(x)\notin[l,r]$ for $a<x<b$ away from the pole.

For the map $\varphi$ in~\eqref{eq:slitMap} write $\av_I W=\re(B_0\circ\varphi)$,
where $B_0$ is holomorphic in the disk and $B_0(0)$ is real.
By symmetry of the boundary data and uniqueness of the solution of the Dirichlet problem,
$B_0(\bar z)=\overline{B_0(z)}$.
Hence $B_0$ is real on the real diameter.
For $0<\tau<1$ the function $C(q)\coloneqq B_0(\tau\varphi(q))$ is bounded in the lower half-plane
and continuous up to its boundary if we take the limiting values from below on the slits.
On the interval $I$ this function is real since $\varphi$ is real there.

By Lemma~\ref{lem:transfer} the function $C$ satisfies~\eqref{transfer}.
Take real parts in this equality.
On the arc $\Gamma_{a,b}$ we obtain $\re(C(\Phi_n(u))\,du)=B_0(\tau\varphi(\chi(x)))\,dx$.
Here for $\tau\to1-$ we have $B_0(\tau\varphi(\chi(x)))\to\av_I W(\chi(x))$.
On the base of the arc $\re C(\Phi_n(x))\to W(\Phi_n(x))$ away from the endpoints and the pole
by the boundary conditions for $\av_I W$.
Since $|\re B_0|\leqslant\|W\|_\infty$, Lebesgue's dominated convergence theorem applied to~\eqref{transfer}
gives~\eqref{eq:baseIdentity}.
\end{proof}

\begin{Assertion}\label{st:balance}
For each continuous real $T$-periodic function $W$ we have the identity
\begin{equation}\label{balance}
 2\int\limits_J W(\chi(x))\,dx
 =
 \int\limits_J W(q)\,dq+\int\limits_J(\mathcal PW)(\chi(x))\,dx.
\end{equation}
\end{Assertion}

\begin{proof}
Fix a continuous real $T$-periodic function $W$.
Lemma~\ref{lem:singleArc} applies on each base.
Outside the bases of the arcs $\Phi_n(x)=\chi(x)$ and $(\mathcal PW)(\chi(x))=W(\chi(x))$.
Thus summing~\eqref{eq:baseIdentity} over all bases in $J$, we obtain
\begin{equation}\label{eq:allBases}
 \int\limits_J W(\Phi_n(x))\,dx=\int\limits_J(\mathcal PW)(\chi(x))\,dx.
\end{equation}
Substituting~\eqref{eq:allBases} into~\eqref{twomeans} gives~\eqref{balance}.
\end{proof}

\smallskip
By periodicity of the integrands the equalities~\eqref{moment} and~\eqref{balance}
hold on any segment $J$ of length $T$.
Add to~\eqref{balance} half of~\eqref{moment}
and move the integral of $(\mathcal PW)(\chi(x))$ to the left-hand side.
We obtain
\begin{equation}\label{key}
 \int\limits_J\left(2W(\chi(x))+\cos\chi(x)-(\mathcal PW)(\chi(x))\right)dx
 =
 \int\limits_J W(q)\,dq-\frac T2\re\{f\}_n.
\end{equation}
For the extremal chosen by Theorem~\ref{th:extremalChoice} we have $\{f\}_n=m_n$.
If the mean of $W$ equals $\frac1e$, then the right-hand side of~\eqref{key} equals
\[
 \frac Te-\frac T2m_n=\frac T2\left(\frac2e-m_n\right).
\]
Consequently, to prove the estimate $m_n\leqslant\frac2e$ it suffices to find one such function $W$
for which
\begin{equation}\label{eq:targetW}
 2W(q)+\cos q\geqslant(\mathcal PW)(q),
 \qquad
 q\in\R.
\end{equation}
The difficulty is that the operator $\mathcal P$ depends on the images of the arcs,
whose positions and lengths are unknown for the chosen extremal.

\section{Two inverse functions for the equality case}
How can we find a function $W$ satisfying~\eqref{eq:targetW}?
Suppose that the identity~\eqref{key} applies to the function $F(-z^n,1)$.
Here $\{F(-z^n,1)\}_n=\frac2e$.
Thus if the mean is $\frac1e$, the right-hand side of~\eqref{key} vanishes.
If we can make the continuous integrand in~\eqref{key} nonnegative,
then for $F(-z^n,1)$ it must vanish identically.
Since by Lemma~\ref{lem:boundary} the function $\chi$ takes all real values,
for $F(-z^n,1)$ equality in~\eqref{eq:targetW} must hold at each $q$.
Outside the images of the arcs $\mathcal PW=W$.
Thus there we necessarily have $W(q)=-\cos q$.
On each arc image $I$ we need $2W+\cos=\av_I W$.

We use the construction of Mira~\cite[\S\,5, Proposition~7, formula~(17)]{Mira}.
We seek a correction to $-\cos q$ using an inverse function.

\subsection{The inverse function in the upper half-plane}
To return from a real value $\chi(x)$ to a point on the arc, we construct the inverse
of $\Phi_n$ above the graph.
Mira proves existence and uniqueness of the preimage by Rouch\'e's theorem
(see~\cite[\S\,3.1]{Mira}).
We use the conformal map of Assertion~\ref{st:rootDisk}.
We need only pass from the exponential back to its exponent.

\begin{Assertion}\label{st:conformal}
The function $\Phi_n$ maps the domain $\Omega_w$ conformally onto $\HH$.
The difference $\Phi_n(u)-u$ is bounded on the closure of $\Omega_w$.
The inverse function $Z$ is continuous in $\overline{\HH}$, with $Z(\chi(x))=x+iw(x)$ and
\begin{equation}\label{Zshift}
 Z(q+T)=Z(q)+T,
 \qquad
 q\in\overline{\HH}.
\end{equation}
\end{Assertion}

\begin{proof}
Fix a function $\Phi_n$ of the form~\eqref{map} whose derivative has on the real axis
in each period $T$ exactly $2m$ zeros counted with multiplicity.
By~\eqref{height} above the graph $\im\Phi_n>0$.
On the closure of $\Omega_w$ the difference $\Phi_n(u)-u$ is bounded by periodicity,
separation of the graph from the poles and uniform convergence of the cotangents to $-i$ as $\im u\to+\infty$.

By Assertion~\ref{st:rootDisk} the function $G$ maps $D_\gamma$ conformally onto $\Delta$.
Denote its inverse by $g$.

For $\im q\geqslant0$ set
\begin{equation}\label{eq:inverseZ}
 Z(q)\coloneqq q+i h\left(g\left(e^{\frac{i(q+\pi)}n}\right)\right).
\end{equation}
Let $\eta\coloneqq e^{\frac{i(q+\pi)}n}$.
From~\eqref{eq:inverseZ}, \eqref{eq:rootMap} and the equality $G(g(\eta))=\eta$ it follows that
\begin{equation}\label{eq:liftInverse}
 e^{\frac{i(Z(q)+\pi)}n}
 =
 \eta\exp\left(-\frac{h(g(\eta))}n\right)
 =
 g(\eta).
\end{equation}
For $\im q>0$ we obtain $0<|\eta|<1$, so that $g(\eta)\in D_\gamma\setminus\{0\}$.
By~\eqref{eq:levelContour} and~\eqref{eq:liftInverse} this means that $\im Z(q)>w(\re Z(q))$.
Now by~\eqref{eq:mapH}, \eqref{eq:liftInverse} and~\eqref{eq:inverseZ}
\[
 \Phi_n(Z(q))=Z(q)-ih(g(\eta))=q.
\]
Conversely, define $z$ by~\eqref{eq:rotatedSubstitution} for $u\in\overline{\Omega_w}$.
It follows from~\eqref{eq:rotatedRoot} that $e^{\frac{i(\Phi_n(u)+\pi)}n}=G(z)$.
Substituting $q\coloneqq\Phi_n(u)$ into~\eqref{eq:inverseZ}, we obtain
\[
 Z(\Phi_n(u))=\Phi_n(u)+ih(g(G(z)))=\Phi_n(u)+ih(z)=u.
\]
In particular, for $u=x+iw(x)$ we obtain $Z(\chi(x))=x+iw(x)$.
Since $g$ is continuous in $\overline\Delta$ and $h$ on $g(\overline\Delta)$,
$Z$ is continuous on $\overline{\HH}$.
Equality~\eqref{Zshift} follows from~\eqref{eq:inverseZ} and the $T$-periodicity of $q\mapsto e^{\frac{i(q+\pi)}n}$.
\end{proof}

\smallskip
Before turning to the Krzyz example, let us see what happens to the derivative of the inverse
near the endpoints of an arc.

\begin{Lemma}\label{lem:endpoint}
On the line away from the images of arc endpoints $Z$ extends holomorphically and $\re Z'>0$.
If $p$ is an endpoint of an arc and $q_0\coloneqq\Phi_n(p)$, then as $q\to q_0$ in $\HH$
\[
 |Z'(q)|=O\left(|q-q_0|^{-\frac23}\right).
\]
\end{Lemma}
\begin{proof}
Fix a real $q$ outside the images of arc endpoints.
By Lemma~\ref{lem:boundary} at the corresponding point of the graph $\re\Phi_n'>0$.
By the inverse function theorem and continuity of $Z$ up to the boundary
we obtain a holomorphic extension with
\[
 \re Z'(q)=\frac{\re\Phi_n'(Z(q))}{|\Phi_n'(Z(q))|^2}>0.
\]

Now let $p$ be an endpoint of an arc.
In the proof of Lemma~\ref{lem:smoothArc} we obtained
\[
 \Phi_n(u)-q_0=\varphi(u)^j,
 \qquad
 j\in\{2,3\},
 \qquad
 \varphi'(p)\ne0.
\]
In this coordinate inversion reduces to taking a root of order $j$.
Thus as $q\to q_0$ we obtain
\[
 Z'(q)=O\left(|q-q_0|^{\frac1j-1}\right)=O\left(|q-q_0|^{-\frac23}\right).
\]
\end{proof}

\subsection{Which intervals correspond to the Krzyz example?}

Denote by $\Phi_*$ the function in~\eqref{map} corresponding to $F(-z^n,1)$.
Set $\omega\coloneqq e^{\frac{2\pi i}n}$.
By the geometric sum formula for $k\in\mathbb N$ we obtain
\[
 \frac1n\sum\limits_{j=0}^{n-1}\omega^{jk}
 =
 \begin{cases}
  1,& n\mid k,\\
  0,& n\nmid k.
 \end{cases}
\]
The points $e^{\frac{i\pi}n}\omega^j$, $j=0,\ldots,n-1$ are the roots of $z^n=-1$.
Expanding the corresponding Schwarz kernels in power series in the disk $\Delta$, we obtain
\begin{equation}\label{eq:rootsAverage}
 \frac1n\sum\limits_{j=0}^{n-1} K(e^{\frac{i\pi}n}\omega^j,z)
 =
 1+2\sum\limits_{k=1}^\infty (-z^n)^k
 =
 \frac{1-z^n}{1+z^n}.
\end{equation}
Thus in~\eqref{eq:rotatedAtoms} for $F(-z^n,1)$ we obtain $m=n$ and $\alpha_j=\frac1n$.
The substitution~\eqref{eq:rotatedSubstitution} gives $-z^n=e^{iu}$.
Substituting~\eqref{eq:rootsAverage} into~\eqref{eq:mapH}, we obtain
\begin{equation}\label{eq:modelPhi}
 \Phi_*(u)=u-i\frac{1+e^{iu}}{1-e^{iu}}=u+\cot\frac u2.
\end{equation}
Formula~\eqref{eq:modelPhi} coincides with the formula for $\Phi_1$ in the example with one pole per period.
Thus for any $n$ it suffices to consider the arc over the interval $\left(-\frac\pi2,\frac\pi2\right)$
and its translates by $2\pi j$, $j\in\mathbb Z$.

Since $\Phi_*'(u)=\frac{\cos u}{\cos u-1}$, in the real period $[-\pi,\pi]$
the derivative vanishes at $\pm\frac{\pi}{2}$ and is negative for $0<|u|<\frac{\pi}{2}$.
Thus in a period $T$ the derivative $\Phi_*'$ has exactly $2n$ simple real zeros.
Thus for $\Phi_*$ we can use Assertion~\ref{st:conformal} and for $F(-z^n,1)$ the identity~\eqref{key}.

Denote by $X$ the inverse of the restriction of $\Phi_*$ to the domain $\Omega_w$
corresponding to $\Phi_*$.
Since $\Phi_*$ is independent of $n$, applying~\eqref{Zshift} for $n=1$ gives
\begin{equation}\label{Xshift}
 X(q+2\pi)=X(q)+2\pi,
 \qquad
 q\in\overline{\HH}.
\end{equation}
By the symmetry $\Phi_*(-\bar u)=-\overline{\Phi_*(u)}$ and uniqueness of the inverse,
$X(-\bar q)=-\overline{X(q)}$.

Set $R\coloneqq\Phi_*\left(\frac{\pi}{2}\right)=1+\frac{\pi}{2}$.
We call the intervals $I_j\coloneqq(-R+2\pi j,R+2\pi j)$, $j\in\mathbb Z$
\emph{comparison intervals}.
They are the images of the arcs for $\Phi_*$.
Each half-open interval of length $T$ contains exactly $n$ centers of these intervals.

\subsection{The second branch of the inverse function}
We need the second inverse function to express the harmonic extension
from the two rays outside the interval $I_0$.
The first function $X$ takes values above the graph.
We seek the second on the other side of the arc.

In~\cite[\S\,4, Lemma~5]{Mira} such a branch is constructed for each arc.
It suffices here to consider one arc for $\Phi_*$.
Instead of the entire domain between the arc and its reflection, consider first its lower half.
This choice has an advantage.
The pole lies on the boundary and as we traverse the boundary its image covers the extended line once.

Denote by $\Lambda$ the domain between the arc above $\left(-\frac{\pi}{2},\frac{\pi}{2}\right)$
for $\Phi_*$ and its reflection in the real axis.

\begin{Lemma}\label{lem:secondBranch}
Each point outside the segment $[-R,R]$ has exactly one preimage in $\Lambda$ under $\Phi_*$.
The inverse function $Y$ is holomorphic and bounded outside the segment and real on the real rays.
Moreover, $Y(-\bar q)=-\overline{Y(q)}$.
The function $Y$ extends continuously from $\HH$ to the line, with
\[
 Y(q)=\overline{X(q)},
 \qquad
 q\in[-R,R].
\]
\end{Lemma}
\begin{proof}
Consider the lower half of $\Lambda$.
Since by~\eqref{height} below the upper arc $\im\Phi_*<0$, by symmetry
in the lower half $\im\Phi_*>0$.
Along the lower arc from left to right $\Phi_*$ increases from $-R$ to $R$ by Lemma~\ref{lem:boundary}.
On the segment from $\frac\pi2$ to $-\frac\pi2$ as we move from right to left
the values of $\Phi_*$ run from $R$ to $+\infty$ and from $-\infty$ to $-R$.
Thus the boundary maps one-to-one onto the extended real axis.

Map $\HH$ onto $\Delta$ by the Cayley transform $q\mapsto\frac{q-i}{q+i}$.
The resulting function has a removable singularity at the pole of $\Phi_*$.
The image of the boundary traverses the circle once.
Since the function is holomorphic and nonconstant, the winding number about points of the disk is one.
By the argument principle each point of the disk has exactly one preimage counted with multiplicity.
Thus $\Phi_*$ maps the lower half of $\Lambda$ conformally onto $\HH$.
By compactness the inverse map is continuous up to the boundary.

By the Schwarz reflection principle extend the inverse across both open rays.
Its values in the lower half-plane fill the upper half of $\Lambda$.
On the rays themselves the preimages are real.
On the segment $[-R,R]$ the limits from above lie on the lower arc
and thus equal $\overline{X(q)}$.
At the endpoints of the segment the limits from both sides coincide.
Since $\Lambda$ is bounded, $Y$ is bounded.
Symmetry of $\Phi_*$ about the imaginary axis and uniqueness of the preimage
give the equality $Y(-\bar q)=-\overline{Y(q)}$.
\end{proof}

\smallskip
The derivatives of both inverse functions may be unbounded near the ends of the slit.
How can we remove this singularity?
We use Mira's formula~\cite[\S\,5, formula~(16)]{Mira}.
We also justify passage to the boundary since we shall subsequently differentiate the boundary values.

\begin{Lemma}\label{lem:sine}
For each of the functions $D_*\in\{X,Y\}$ in $\HH$ and on the line we have the equality
\begin{equation}\label{sine}
 (\sin D_*)'=\cos D_*-1.
\end{equation}
On the line we take the limits from above.
\end{Lemma}
\begin{proof}
Choose and fix $D_*\in\{X,Y\}$.
Differentiating $\Phi_*(D_*(q))=q$ in $\HH$ and substituting $\Phi_*'(u)=\frac{\cos u}{\cos u-1}$, we obtain
\[
 (\sin D_*(q))'=\cos D_*(q)D_*'(q)=\cos D_*(q)-1.
\]
This proves~\eqref{sine} in $\HH$.
For real $a<b$ and $y>0$ we obtain from~\eqref{sine}
\[
 \sin D_*(b+iy)-\sin D_*(a+iy)
 =
 \int\limits_a^b(\cos D_*(t+iy)-1)\,dt.
\]
As $y\to0+$ the integrand converges uniformly on $[a,b]$ by continuity of $D_*$.
Passing to the limit and differentiating with respect to $b$ gives~\eqref{sine}
for the boundary values, including the endpoints.
\end{proof}
\begin{center}
\begin{tikzpicture}[font=\small,>=stealth]
 \begin{scope}[x=1.05cm,y=1cm]
  \fill[blue!8] (-2.9,0) rectangle (2.9,1.56);
  \draw[->] (-3.05,0) -- (3.15,0) node[above] {$\re q$};
  \draw[->] (0,-.7) -- (0,1.85) node[above] {$\im q$};
  \draw[very thick,blue!55!black] (-2.57,0) -- (2.57,0);
  \fill (-2.57,0) circle (1.3pt) node[below] {$-R$};
  \fill (2.57,0) circle (1.3pt) node[below] {$R$};
  \fill (1.85,0) circle (1.3pt) node[below] {$q_0$};
  \draw[->] (1.85,1.29) -- (1.85,.12);
  \node at (-1.3,.91) {$\HH$};
  \node[below left] at (0,0) {$0$};
 \end{scope}
 \draw[->] (3.69,.17) -- (5.09,1.12) node[midway,above] {$X$};
 \draw[->] (3.69,-.17) -- (5.09,-1.12) node[midway,below] {$Y$};
 \begin{scope}[shift={(7.82cm,0)},scale=.98]
  \def\arcup{(-1.571,0) .. controls (-1.571,.865) and (-.862,1.543) .. (0,1.543)
           .. controls (.862,1.543) and (1.571,.865) .. (1.571,0)}
  \fill[blue!8] (-2.4,0) -- \arcup -- (2.4,0) -- (2.4,1.98) -- (-2.4,1.98) -- cycle;
  \fill[orange!14] (0,0) ellipse (1.571 and 1.543);
  \draw[->] (-2.48,0) -- (2.6,0) node[right] {$\re u$};
  \draw[->] (0,-1.8) -- (0,2.1) node[above] {$\im u$};
  \draw[very thick,blue!55!black] \arcup;
  \draw[very thick,orange!60!black,yscale=-1] \arcup;
  \draw[dashed] (1.11,1.09) -- (1.11,-1.09);
  \fill (1.11,1.09) circle (1.35pt) node[above right] {$X(q_0)$};
  \fill (1.11,-1.09) circle (1.35pt) node[below right] {$Y(q_0)$};
  \node at (-.67,.54) {$\Lambda$};
  \node[below left] at (-1.57,0) {$-\frac\pi2$};
  \node[below right] at (1.57,0) {$\frac\pi2$};
 \end{scope}
\end{tikzpicture}\par\nopagebreak
{\small As $q$ approaches a point $q_0\in I_0$ from above, $X(q)$ tends to a point on the upper arc
and $Y(q)$ to its reflection on the lower arc.}
\end{center}

On the real axis outside the union of the comparison intervals $X$ is real.
Hence the imaginary part of $\sin X$ vanishes there.
This is precisely the correction to $-\cos q$ that we need.
The factor $\frac1e$ will remove the singularity at zero when we pass to the disk.

Introduce the function $\sigma(q)\coloneqq \frac1e\im\sin X(q)$ on the line.
By symmetry of $X$ the function $\sigma$ is even.
By~\eqref{Xshift} the function $\sigma$ has period $2\pi$.
For $q\in I_0$ set $x\coloneqq\re X(q)$ and $y\coloneqq\im X(q)$.
Then $|x|<\frac{\pi}{2}$ and $y>0$.
Hence $e\sigma(q)=\cos x\sinh y>0$.
Outside the union of the comparison intervals $\sigma=0$.

To estimate both coordinates of a point on the arc later, we relate them to its image.

\begin{Lemma}\label{lem:modelCoordinates}
Let $q\in I_0$, $X(q)=x+iy$.
Then
\begin{equation}\label{eq:modelCoordinates}
 \cos x=\cosh y-\frac{\sinh y}y,
 \qquad
 q=x+\frac{y\sin x}{\sinh y}.
\end{equation}
As $q$ increases from zero to $R$, the abscissa $x$ increases from zero to $\frac\pi2$
and the ordinate $y$ decreases to zero.
For $q=0$ we have $y\tanh\frac y2=1$.
\end{Lemma}
\begin{proof}
Fix $q\in I_0$.
By~\eqref{eq:modelPhi}
\[
 q=x+\frac{\sin x}{\cosh y-\cos x}
 +i\left(y-\frac{\sinh y}{\cosh y-\cos x}\right).
\]
The imaginary part vanishes, giving both equalities in~\eqref{eq:modelCoordinates}.
By Lemma~\ref{lem:boundary} the function $x$ is strictly increasing.
By symmetry of $X$ for $q=0$ we obtain $x=0$.
Substituting $u=iy$ into~\eqref{eq:modelPhi} for $\Phi_*(u)=0$ gives $y=\coth\frac y2$.

As $x$ increases from zero to $\frac\pi2$, the quantity $\cos x$ decreases.
Hence by~\eqref{eq:modelCoordinates} the quantity $y$ also decreases since
\[
 \cosh y-\frac{\sinh y}y
 =
 \sum\limits_{k=1}^\infty\frac{2k}{(2k+1)!}y^{2k}.
\]
\end{proof}

\smallskip
Thus for $W$ in~\eqref{eq:targetW} we take the function
\begin{equation}\label{eq:choiceU}
 U(q)\coloneqq\sigma(q)-\cos q.
\end{equation}
For the left-hand side of~\eqref{eq:targetW} introduce the notation
\begin{equation}\label{eq:choiceV}
 V(q)\coloneqq 2U(q)+\cos q=U(q)+\sigma(q).
\end{equation}
Outside the arc images the inequality~\eqref{eq:targetW} now reduces to $\sigma(q)\geqslant0$.
On each arc image $I$ it takes the form $V(q)\geqslant\av_I U(q)$.
Thus we need to compute the mean of $U$ and compare $V$ with $\av_I U$.

\subsection{The mean of \texorpdfstring{$U$}{U}}
To use~\eqref{key} we must find the mean of $U$.
It was computed by Mira~\cite[\S\,5, Proposition~7]{Mira} and Zhang~\cite[\S\,3.1, Lemma~3.1]{Zhang}.
Following Zhang we determine the mean from the value of a holomorphic function at zero
(see~\cite[proof of Lemma~3.1, formulas~(3.5)--(3.8)]{Zhang}).
We shall also need this function to estimate the Abel integral.

Why pass to the disk?
For $\eta=e^{iq}$ we obtain $|\eta|=e^{-\im q}$ and the mean over a period becomes the mean over a circle.
Since $X(q+2\pi)=X(q)+2\pi$, the number $w\coloneqq e^{iX(q)}$ depends only on $\eta$.
From~\eqref{eq:modelPhi} for $u=X(q)$ it follows that
\[
 \eta=w\exp\frac{1+w}{1-w}.
\]
We begin by inverting this relation without using the properties of $X$.

\begin{Lemma}\label{lem:inverseDisk}
For each $\eta\in\Delta$ the equation $w=\eta F(w,1)$ has exactly one solution $w=P(\eta)$ in $\Delta$.
The function $P$ is holomorphic in $\Delta$, $P(0)=0$ and
\begin{equation}\label{implicit}
 \eta=P\exp\frac{1+P}{1-P},
 \qquad
 \eta P'(1+P^2)=P(1-P)^2.
\end{equation}
Its coefficients $p_k\coloneqq\{P\}_k$ are real and for $k\in\mathbb N$ satisfy
\begin{equation}\label{eq:inverseCoefficients}
 p_k=\frac1k\{F(\cdot,k)\}_{k-1},
 \qquad
 |p_k|\leqslant\frac1k.
\end{equation}
In particular, $p_1=\frac1e$, $p_2=-\frac2{e^2}$.
\end{Lemma}
\begin{proof}
Fix $\eta\in\Delta$.
On each circle $|w|=r$ where $|\eta|<r<1$ we have $|\eta F(w,1)|<r$.
By Rouch\'e's theorem the equation has precisely one root counted with multiplicity in the disk $|w|<r$.
Since $r$ can be arbitrarily close to one, the root is unique in $\Delta$ and simple.
By the implicit function theorem it depends holomorphically on $\eta$.
Differentiating the first equality in~\eqref{implicit} gives the second.

Since $P'(0)=F(0,1)=\frac1e$, we can make the substitution $w=P(\eta)$ in the residue.
For every $k\in\mathbb N$ we obtain
\[
 kp_k=\mathop{\rm res}\limits_{\eta=0}\frac{P'(\eta)}{\eta^k}
 =
 \mathop{\rm res}\limits_{w=0}\frac{F(w,k)}{w^k}=\{F(\cdot,k)\}_{k-1}.
\]
The coefficients $F(\cdot,k)$ are real.
By the Cauchy estimate for $r\to1-$ their moduli do not exceed one.
Substituting $k=1$ and $k=2$ into~\eqref{eq:inverseCoefficients} yields the stated values.
\end{proof}

\smallskip
For $q\in\HH$ the number $e^{iX(q)}$ belongs to $\Delta$.
By Lemma~\ref{lem:inverseDisk} it coincides with $P(e^{iq})$.
By continuity of $X$ and by~\eqref{Xshift} the formula $P(e^{iq})=e^{iX(q)}$ defines a continuous
extension of $P$ to the circle.
Since $\frac1e\im\sin X(q)=\re\left(-\frac ie\sin X(q)\right)$,
to compute the mean in~\eqref{eq:choiceU} it is natural to set
\begin{equation}\label{eq:functionA}
 A(\eta)\coloneqq\frac{P(\eta)^{-1}-P(\eta)}{2e}-\frac{\eta+\eta^{-1}}2,
 \qquad
 0<|\eta|\leqslant1.
\end{equation}
The two fractions with poles at zero enter with opposite signs.
To check whether their principal parts cancel, multiply $A$ by $\eta$.

\begin{Assertion}\label{st:mean}
The function $A$ extends holomorphically to zero, $A(0)=\frac1e$, and
\begin{equation}\label{eq:meanProduct}
 (\eta A(\eta))'=\frac{1-P(\eta)}e-\eta.
\end{equation}
The functions $A$ and $A'$ are continuous in $\overline\Delta$.
For $q\in\R$ the following equalities hold
\begin{equation}\label{trace}
 A(e^{iq})=-\frac{i\sin X(q)}e-\cos q,
 \qquad
 \re A(e^{iq})=U(q).
\end{equation}
On each segment $J$ of length $T$ we have
\begin{equation}\label{average}
 \int\limits_J U(q)\,dq=\frac Te.
\end{equation}
\end{Assertion}
\begin{proof}
Fix $\eta\in\Delta$ and set $w\coloneqq P(\eta)$.
By~\eqref{eq:functionA} and~\eqref{implicit} for $\eta\ne0$ we have
\[
 \eta A(\eta)=\frac{1-w^2}{2e}\exp\frac{1+w}{1-w}-\frac{1+\eta^2}2.
\]
On the right for $\eta=0$ we obtain zero.
Thus the singularity of $A$ at zero is removable.

Find the derivative of $(1-w^2)\exp\frac{1+w}{1-w}$ with respect to $\eta$,
where $\eta=w\exp\frac{1+w}{1-w}$.
Since
\begin{align*}
 \frac d{dw}\left((1-w^2)\exp\frac{1+w}{1-w}\right)
 &=
 \frac{2(1+w^2)}{1-w}\exp\frac{1+w}{1-w},\\
 \frac d{dw}\left(w\exp\frac{1+w}{1-w}\right)
 &=
 \frac{1+w^2}{(1-w)^2}\exp\frac{1+w}{1-w},
\end{align*}
the ratio of the derivatives equals $2(1-w)$.
This gives~\eqref{eq:meanProduct}.
For $\eta=0$ this yields $A(0)=\frac1e$.
From~\eqref{eq:functionA} and~\eqref{eq:meanProduct} we obtain continuity of $A$ and $A'$ up to the circle
since $P(e^{iq})=e^{iX(q)}\ne0$ for $q\in\R$.

Setting $\eta=e^{iq}$ in~\eqref{eq:functionA} and using $P(e^{iq})=e^{iX(q)}$
and~\eqref{eq:choiceU} we obtain~\eqref{trace}.
By the mean value property, over each period of length $2\pi$ the mean of $U$ equals $\re A(0)=\frac1e$.
Since $T=2\pi n$, we have~\eqref{average}.
\end{proof}

\smallskip
The computation of the mean also gave us the other coefficients.
How fast do they decay?

\begin{Corollary}\label{cor:modelSeries}
On the real axis we have the expansion
\[
 U(q)=\frac1e-\frac{1+e^{-2}}2\cos q
 -\sum\limits_{k=2}^\infty\frac{p_k}{e(k+1)}\cos(kq),
\]
where the series converges absolutely and uniformly.
\end{Corollary}
\begin{proof}
Fix $k\in\mathbb N$.
In~\eqref{eq:meanProduct} the coefficient of order $k$ on the left equals $(k+1)\{A\}_k$.
For $k=1$ the right-hand side gives $-1-\frac1{e^2}$ and for $k\geqslant2$ it gives $-\frac{p_k}e$.
By~\eqref{eq:inverseCoefficients} for $k\geqslant2$ the modulus of $\{A\}_k$ is at most
$\frac1{ek(k+1)}$.
Thus the Taylor series of $A$ converges absolutely and uniformly on the closed disk.
It remains to take real parts on the circle and use~\eqref{trace}.
\end{proof}

\subsection{Boundary values of the auxiliary function}
It remains to see how to compare $V$ and $\av_I U$.
On $I_0$ the values of $\sin Y$ and $\sin X$ are complex conjugates, while on the complementary rays $Y$ is real.
Thus adding $\frac1e\sin Y$ to $-iA(e^{iq})$ allows us to change the imaginary part
on $I_0$ while preserving its values on both rays.
Set $\sigma_0\coloneqq\sigma$ on $I_0$ and $\sigma_0\coloneqq0$ outside this interval.

Introduce the function
\begin{equation}\label{eq:functionC}
 C_*(q)\coloneqq-iA(e^{iq})+e^{-1}\sin Y(q),
 \qquad
 q\in\HH.
\end{equation}

On the line set
\begin{equation}\label{eq:functionL}
 L_*(q)\coloneqq e^{-1}\re(\sin Y(q)-\sin X(q)).
\end{equation}
Here for $Y$ we take the limits from above.

For $t\geqslant R$ set $\xi(t)\coloneqq Y(t)$.
This is the inverse of the restriction of $\Phi_*$ to $\left(0,\frac{\pi}{2}\right]$.

We compute the boundary values of the difference obtained using the two inverses
(cf.~\cite[\S\,6.1, formulas~(21), (22)]{Mira}).
We also need the sign of the derivative of $L_*'$ between two adjacent comparison intervals.

\begin{Lemma}\label{lem:trace}
The function $C_*$ is bounded and holomorphic in $\HH$ and its continuous boundary values are
$L_*-i(U+\sigma_0)$.
The function $L_*$ is odd, continuously differentiable and vanishes on $[-R,R]$.
For $t>R$ we have $eL_*'(t)=\cos\xi(t)-\re\cos X(t)$.
On the adjacent interval we have the inequality
\begin{equation}\label{increase}
 eL_*'(t)=\cos\xi(t)-\cos X(t)>0,
 \qquad
 R<t<2\pi-R.
\end{equation}
\end{Lemma}

\begin{proof}
Fix the functions $X$ and $Y$ of Lemma~\ref{lem:secondBranch}.
Boundedness and holomorphy of $C_*$ follow from Assertion~\ref{st:mean} and Lemma~\ref{lem:secondBranch}.
By Lemma~\ref{lem:secondBranch} for real $q$ we have
\begin{equation}\label{eq:imagY}
 \im\sin Y(q)=-e\sigma_0(q).
\end{equation}
Substituting~\eqref{trace} into~\eqref{eq:functionC} and using~\eqref{eq:functionL} and~\eqref{eq:imagY}, we obtain
\[
 C_*(q)
 =
 \frac{\sin Y(q)-\sin X(q)}e+i\cos q
 =
 L_*(q)-i(\sigma_0(q)+\sigma(q)-\cos q)
 =
 L_*(q)-i(\sigma_0(q)+U(q)).
\]

By the symmetry of $X$ and $Y$ about the imaginary axis $L_*$ is odd.

Since on $I_0$ the limits of $Y$ and $X$ from above are complex conjugates,
$L_*$ vanishes on $I_0$.
By continuity $L_*$ vanishes on the whole segment $[-R,R]$.

It follows from~\eqref{sine} that $L_*$ is continuously differentiable.
Subtracting the derivatives of the two sines in~\eqref{eq:functionL}, we obtain for $t>R$
\[
 eL_*'(t)=\cos\xi(t)-\re\cos X(t).
\]

On the interval $\left[\frac{\pi}{2},\frac{3\pi}{2}\right]$ the function $\Phi_*$ is strictly increasing
and
\[
 \Phi_*\left(\frac{\pi}{2}\right)\eqqcolon R,
 \qquad
 \Phi_*\left(\frac{3\pi}{2}\right)=2\pi-R.
\]
Fix $t\in(R,2\pi-R)$.
Then
\[
 0<\xi(t)<\frac{\pi}{2}<X(t)<\frac{3\pi}{2}.
\]
Hence $\cos\xi(t)>0>\cos X(t)$, proving~\eqref{increase}.
\end{proof}

\section{Harmonic extension and divided differences}

We return to the inequality~\eqref{eq:targetW}.
For $W$ take the function $U$ in~\eqref{eq:choiceU}.
By~\eqref{average} its mean equals $\frac1e$ and by~\eqref{eq:choiceV} the left-hand side of~\eqref{eq:targetW} equals
$V$.
By the definition of $\mathcal P$, outside the arc images $\mathcal PU\coloneqq U$.
Since $V-U=\sigma\geqslant0$, it remains to compare $V$ and $\av_I U$ on each arc image.
We know neither its location nor its length.
Following Mira's method~\cite[\S\,6]{Mira}, we make the comparison for all bounded intervals at once.

\subsection{The integral of a divided difference}
Let $I\coloneqq(l,r)$ be an arbitrary bounded interval.

Recall that $W_I(x)\coloneqq\sqrt{(x-l)(r-x)}$ for $x\in I$ and that $\av_I U$ is the harmonic extension
of $U$ from the rays $(-\infty,l]$ and $[r,+\infty)$ to the plane slit along these rays.
First we express the difference between a boundary value and its harmonic extension from the two rays
in terms of a divided difference of the conjugate function.
We derive the formula of~\cite[\S\,6.1, Lemma~8]{Mira} in two steps.
In Assertion~\ref{st:difference} we isolate the part of the argument independent of the choice of $U$,
and in Corollary~\ref{cor:divided} we apply it to $C_*$.

How do we obtain the integral of a divided difference?
Map the point at which we want to evaluate the extension to the center of the disk.
In the disk it suffices to compare the value at the center with the mean over a semicircle.

\begin{Lemma}\label{lem:semicircle}
Let $C=L_1-iJ_1$ with real $L_1$, $J_1$ be bounded and holomorphic in the upper half-disk
$|z|<1$, $\im z>0$.
Suppose it extends continuously to the open diameter and to the upper semicircle
except at finitely many points of the latter.
If $L_1$ is differentiable at zero along the diameter, then
\begin{equation}\label{eq:semicircle}
 J_1(0)-\frac1\pi\int\limits_0^\pi J_1(e^{i\theta})\,d\theta
 =
 \frac1\pi\int\limits_0^1\frac{L_1(s)-L_1(-s)}s\,ds.
\end{equation}
\end{Lemma}
\begin{proof}
Fix $0<\varepsilon<r<1$.
Increase the radius of the semicircle from $\varepsilon$ to $r$.
For $z=se^{i\theta}$ the Cauchy--Riemann equations in polar coordinates give
\[
 s\frac{\partial J_1}{\partial s}=\frac{\partial L_1}{\partial\theta}.
\]
Divide both sides by $s$ and integrate over the rectangle
$\varepsilon\leqslant s\leqslant r$, $\delta\leqslant\theta\leqslant\pi-\delta$,
where $0<\delta<\frac\pi2$.
On the left integrate first with respect to $s$ and on the right with respect to $\theta$.
Letting $\delta$ tend to zero and using continuity on the diameter, we obtain
\[
 \int\limits_0^\pi
 \bigl(J_1(\varepsilon e^{i\theta})-J_1(re^{i\theta})\bigr)\,d\theta
 =
 \int\limits_\varepsilon^r\frac{L_1(s)-L_1(-s)}s\,ds.
\]
On the right the integrand has a finite limit $2L_1'(0)$ at zero.
On the left for $\varepsilon\to0+$ and $r\to1-$ we can apply Lebesgue's dominated convergence theorem.
Dividing by $\pi$, we obtain~\eqref{eq:semicircle}.
\end{proof}

\begin{Assertion}\label{st:difference}
Let $C$ be bounded and holomorphic in $\HH$ and continuous up to the line.
On the line let $C=L_1-iJ_1$,
where $L_1$ and $J_1$ are real.
Suppose $L_1$ is continuously differentiable on $I$.
Then for $x\in I$
\begin{equation}\label{difference}
 J_1(x)-\av_I J_1(x)=\frac{W_I(x)}{\pi}
 \int\limits_l^r\frac{L_1(t)-L_1(x)}{(t-x)W_I(t)}\,dt.
\end{equation}
\end{Assertion}

\begin{proof}
Fix $x\in I$.
Modify the mapping~\eqref{eq:slitMap} so that $x$ maps to the center of the disk.
Set
\[
 u\coloneqq\sqrt{\frac{z-l}{r-z}},
 \qquad
 \re u>0,
 \qquad
 c\coloneqq\sqrt{\frac{x-l}{r-x}},
 \qquad
 \zeta\coloneqq\frac{u-c}{u+c}.
\]
Then $\Omega_I$ maps onto the disk, $\HH$ onto the upper half-disk,
and the interval $I$ onto the diameter $(-1,1)$ preserving orientation.
Thus to the function $C(z)$ of the variable $\zeta$ we can apply Lemma~\ref{lem:semicircle}.
On the open semicircle only the image of infinity can be exceptional.

The mean of the boundary values of $J_1$ on the upper semicircle equals $\av_I J_1(x)$.
Indeed, we prescribe the same values on both banks of each slit.
By symmetry the means over the two semicircles coincide, and by the Poisson formula
their arithmetic mean equals the value of the harmonic extension at the center.

On the right of~\eqref{eq:semicircle} subtract from both values on the diameter the quantity $L_1(x)$.
By the substitution $s\mapsto-s$ transfer the second term to the left half of the diameter.
It remains to return to the variable $z=t\in I$.
Differentiating $u^2=\frac{t-l}{r-t}$ and subtracting $c^2$ from $u^2$, we obtain
\[
 \frac{d\zeta}{\zeta}=\frac{2c\,du}{u^2-c^2}
 =
 \frac{c(r-x)}{u(r-t)}\frac{dt}{t-x}
 =
 \frac{W_I(x)}{W_I(t)}\frac{dt}{t-x}.
\]
The factor $L_1(t)-L_1(x)$ removes the singularity at $t=x$.
Substitution into~\eqref{eq:semicircle} gives~\eqref{difference}.
\end{proof}

\begin{Corollary}\label{cor:divided}
At each point $x\in I$ we have
\begin{equation}\label{divided}
 V(x)-\av_I U(x)=\sigma(x)-\sigma_0(x)+\av_I\sigma_0(x)
 +
 \frac{W_I(x)}{\pi}\int\limits_l^r\frac{L_*(t)-L_*(x)}{(t-x)W_I(t)}\,dt.
\end{equation}
If $I=I_j$, then $V=\av_I U$ on $I$.
\end{Corollary}

\begin{proof}
Fix an interval $I$ and a point $x\in I$.
By Lemma~\ref{lem:trace} the function $C_*$ is bounded and holomorphic in $\HH$ with continuous boundary values
$L_*-i(U+\sigma_0)$, where $L_*$ is continuously differentiable.
In Assertion~\ref{st:difference} set $C\coloneqq C_*$, $L_1\coloneqq L_*$ and $J_1\coloneqq U+\sigma_0$.
To see which terms are added to the integral in~\eqref{difference},
use linearity of $\av_I$ and the equality~\eqref{eq:choiceV}.
We obtain
\begin{equation}\label{eq:compareExpansion}
\begin{aligned}
 V(x)-\av_I U(x)
 &=
 U(x)+\sigma_0(x)-\av_I(U+\sigma_0)(x)
 +\\
 &+
 \sigma(x)-\sigma_0(x)+\av_I\sigma_0(x).
\end{aligned}
\end{equation}
By Assertion~\ref{st:poisson} all terms involving $\av_I$ use the same
density from~\eqref{poisson}.
Replacing the first line on the right of~\eqref{eq:compareExpansion}
using~\eqref{difference}, we obtain~\eqref{divided}.

Let $I=I_0$.
By the definition of $\sigma_0$ the difference $\sigma(x)-\sigma_0(x)$ vanishes.
Since outside $I_0$ the function $\sigma_0$ vanishes, by~\eqref{poisson} we have $\av_{I_0}\sigma_0(x)=0$.
By Lemma~\ref{lem:trace} the function $L_*$ vanishes on $[-R,R]$.
Thus the integral in~\eqref{divided} vanishes.
Hence $V=\av_{I_0}U$ on $I_0$.

Translate the interval $I_0$ by $2\pi j$.
By periodicity of $U$ and $V$ and by~\eqref{poisson} we obtain $V=\av_{I_j}U$ on $I_j$.
\end{proof}

\subsection{Comparison on a symmetric interval}

Consider the interval $G_0\coloneqq(R,2\pi-R)$ and set $\delta\coloneqq\pi-R$.
On $G_0$ both $U$ and $V$ equal $-\cos$.
Nevertheless their harmonic extensions from the rays complementary to $G_0$ may differ
since on the comparison intervals $U<V$.
Why do we need the extension of the larger function?
If $G_0\subset I$, the function $\av_I U$ is already harmonic in $\Omega_{G_0}$.
Hence extension from the rays across $G_0$ leaves it unchanged.
We show that the same procedure strictly decreases the values of $V$ inside $G_0$.

Why is it useful here to add the values of the integrand at symmetric points?
The denominators of the divided differences have different factors, and adding the fractions
gives a difference of squares of distances from the center.

\begin{Lemma}\label{lem:chord}
Under the hypotheses of Assertion~\ref{st:difference} let $I=(b-\delta,b+\delta)$, $\delta>0$
and suppose that $M(s)\coloneqq L_1(b+s)$ is odd for $|s|<\delta$.
Suppose that for $0\leqslant s\leqslant\delta$ we have $M(s)=a f_1(s)-\sin s$,
where $a>0$, the function $f_1$ is continuous and concave, $f_1(0)=0$, $f_1(\delta)=1$
and $f_1'(s)\geqslant1$ for $0<s<\delta$.
Then for $|s|<\delta$
\[
 J_1(b+s)-\av_I J_1(b+s)
 \geqslant
 \left(\frac a2\left(1+\frac1\delta\right)-1\right)\sqrt{\delta^2-s^2}.
\]
\end{Lemma}
\begin{proof}
Fix $s$, $|s|<\delta$.
In~\eqref{difference} for $x=b+s$ add the divided differences at $b+t$ and $b-t$.
By oddness of $M$ for $0<t<\delta$, $t\ne|s|$ we obtain
\begin{equation}\label{eq:pairedDifference}
 \frac{M(t)-M(s)}{t-s}+\frac{M(-t)-M(s)}{-t-s}
 =
 2\frac{tM(t)-sM(s)}{t^2-s^2}.
\end{equation}

The graph of the concave function $f_1$ lies on or above the chord with endpoints $(0,0)$ and $(\delta,1)$.
Hence $f_1(t)\geqslant\frac t\delta$.
Since $f_1'(t)\geqslant1$, $\sin t\leqslant t$ and $\cos t\leqslant1$, we have
\[
 (tM(t))'=a(f_1(t)+tf_1'(t))-\sin t-t\cos t
 \geqslant
 \left(a\left(1+\frac1\delta\right)-2\right)t.
\]
Integrate from the smaller of $|s|$, $t$ to the larger.
By evenness of $tM(t)$ the right-hand side of~\eqref{eq:pairedDifference}
is at least $a\left(1+\frac1\delta\right)-2$ in either order of the two numbers.
To obtain the required estimate from~\eqref{difference} it remains to note that
\[
 W_I(b\pm t)=\sqrt{\delta^2-t^2},
 \qquad
 \int\limits_0^\delta\frac{dt}{\sqrt{\delta^2-t^2}}=\frac\pi2.
\]
\end{proof}

\begin{Lemma}\label{lem:gap}
On the interval between two adjacent comparison intervals we have the inequality
\begin{equation}\label{gap}
 V(\pi+s)-\av_{G_0}V(\pi+s)
 \geqslant
 \left(\frac{1+\frac1\delta}e-1\right)\sqrt{\delta^2-s^2}>0,
 \qquad
 |s|<\delta.
\end{equation}
\end{Lemma}
\begin{proof}
Fix an interval $G_0=(R,2\pi-R)$.
To apply~\eqref{difference} for $J_1=V$ we find a holomorphic function
whose imaginary part on the line is $-V$.
By~\eqref{eq:choiceV} we obtain $V(q)=2U(q)+\cos q$.
By~\eqref{trace} the first term is the real part of $2A(e^{iq})$ and the second is the real part of $e^{iq}$.
Thus set $C(q)\coloneqq-i(2A(e^{iq})+e^{iq})$.
By Assertion~\ref{st:mean} and the definition of $A$ the function $A$ is holomorphic in $\Delta$ and continuous in
$\overline\Delta$.
Since $e^{iq}\in\Delta$ for $q\in\HH$ and $e^{iq}\in\overline\Delta$ for $q\in\overline{\HH}$,
$C$ is bounded and holomorphic in $\HH$ and continuous up to the line.
By~\eqref{trace} its boundary values at $\pi+s$ equal $M(s)-iV(\pi+s)$, where
\[
 M(s)\coloneqq-2e^{-1}\re\sin X(\pi+s)-\sin s.
\]
It follows from~\eqref{sine} and continuity of $X$ that $M$ is continuously differentiable on the whole line.
Thus the hypotheses of Assertion~\ref{st:difference} hold.

For $|s|\leqslant\delta$ set $h(s)\coloneqq X(\pi+s)-\pi$.
From~\eqref{eq:modelPhi} we obtain
\[
 s=h(s)-\tan\frac{h(s)}2,
 \qquad
 |h(s)|\leqslant\frac\pi2.
\]
Hence $h$ is odd and on the segment $[0,\delta]$ increases from zero to $\frac\pi2$.
Thus
\[
 M(s)=\frac2e\sin h(s)-\sin s.
\]

For $0\leqslant s\leqslant\delta$ set $f_1(s)\coloneqq\sin h(s)$.
By~\eqref{sine} the derivative $f_1'(s)=1+\cos h(s)$ decreases from two to one.
Thus $f_1$ is concave and satisfies all the hypotheses of Lemma~\ref{lem:chord}.
Applying it for $a=\frac2e$ and $b=\pi$, we obtain~\eqref{gap}.
The factor is positive by the inequalities $\delta<\frac47$ and $e<\frac{11}4$.
\end{proof}

\smallskip
Thus we have established the comparison for two types of intervals.
On $I_j$ the extension of $U$ coincides with $V$, while on the intervening interval
even the extension of the larger function $V$ is strictly less than $V$.
What if an endpoint of an arbitrary interval lies outside $I_j$?
In~\eqref{divided} we shall also have to estimate the part of the integral where $L_*$ no longer vanishes.

\section{The sign of the Abel integral}
To compare $V$ and $\av_I U$ on an arbitrary interval $I\coloneqq(l,b)$ we need
the sign of the integral of $L_*$.
Why does an Abel integral arise in a coefficient problem?
Let us see what happens when the right endpoint of $I$ moves beyond $I_0=(-R,R)$.
Let $l<x<R<b$ and $x\in I_0$.
By Lemma~\ref{lem:trace} on the entire segment $[-R,R]$ the function $L_*$ vanishes.
In particular, $L_*(x)=0$.
In~\eqref{divided} of Corollary~\ref{cor:divided} the difference $V(x)-\av_I U(x)$ contains a term
involving the integral of a divided difference of $L_*$.
As long as $t$ remains in $I_0$ both $L_*(t)$ and $L_*(x)$ vanish.
Beyond the right endpoint of $I_0$ only one term $L_*(t)$ remains in the numerator.
On the portion $R<t<b$ we extract from the integrand a factor independent of $x$ and $l$.
\begin{equation}\label{factorAbel}
 \frac{L_*(t)}{(t-x)\sqrt{(t-l)(b-t)}}
 =
 \frac{L_*(t)}{(t+R)\sqrt{b-t}}\cdot\frac{t+R}{(t-x)\sqrt{t-l}}.
\end{equation}
Why in~\eqref{factorAbel} did we multiply and divide by precisely $t+R$?
Since $x>-R$, the quantity
\[
 \frac{t+R}{t-x}=1+\frac{R+x}{t-x}
\]
is positive and decreasing in $t$.
The factor $\frac1{\sqrt{t-l}}$ has the same property.
By Lemma~\ref{lem:decrease} to prove positivity of the integral of the product in~\eqref{factorAbel}
it suffices to establish positivity of the integral of the first factor
for each right endpoint $b>R$.
This eliminates both the point $x$ and the left endpoint $l$ from the problem.

\smallskip
For $b>R$ set
\begin{equation}\label{abel}
 B(b)\coloneqq\int\limits_R^b\frac{L_*(t)}{(t+R)\sqrt{b-t}}\,dt.
\end{equation}
Also set $B(R)\coloneqq0$.

We prove that $B(b)>0$ for all $b>R$.
Knowing the sign of the derivative of $L_*'$ from~\eqref{increase} does not suffice
since for $b>2\pi-R$ the range of integration extends beyond $(R,2\pi-R)$.
We use a device of Mira~\cite[\S\,6.2, Lemma~9 and Appendix~A]{Mira}.
Replace $t+4$ in the denominator by $t+R$ while keeping the last factor in~\eqref{factorAbel} decreasing.
This requires new estimates of the integrals.
For $b\geqslant2\pi$ we distinguish two cases according to
how accurately we can estimate the contribution of the right vertical ray.
The outcome will be Assertion~\ref{st:abel}.

In Lemmas~\ref{lem:abelSign}, \ref{lem:abelFirst} and~\ref{lem:abelSecond} we use
results and techniques of Mira~\cite[\S\,A.1, start of the section, formula~(29) and the argument after~(30)]{Mira}.
For $t\in\R$ set $p(t)\coloneqq\re\sin X(t)$.

For $t\geqslant R$ set $s_*(t)\coloneqq\sin\xi(t)$.
Since $\xi(t)=Y(t)$ is real for $t\geqslant R$, by~\eqref{eq:functionL}
\begin{equation}\label{eq:abelSplit}
 eL_*(t)=\sin\xi(t)-\re\sin X(t)=s_*(t)-p(t).
\end{equation}

\begin{Lemma}\label{lem:abelSign}
For $R<t\leqslant2\pi$ we have $L_*(t)>0$.
\end{Lemma}

\begin{proof}
Let $R<t\leqslant\pi$.
By~\eqref{increase} the function $L_*$ is strictly increasing on $[R,\pi]$.
Since $L_*(R)=0$, we have $L_*(t)>0$.

Now let $\pi<t\leqslant2\pi$.
By Lemma~\ref{lem:boundary} and Assertion~\ref{st:conformal} the function $\re X$ is strictly increasing on the line.
By symmetry of $X(-q)=-\overline{X(q)}$ for $q\in\R$ and the equality~\eqref{Xshift}
we have $\re X(\pi)=\pi$ and $\re X(2\pi)=2\pi$.
Hence $\pi<\re X(t)\leqslant2\pi$.
The formula for the sine of a complex number gives
\[
 p(t)=\sin(\re X(t))\cosh(\im X(t))\leqslant0.
\]
Since $0<\xi(t)<\frac{\pi}{2}$, we have $s_*(t)>0$.
Hence by~\eqref{eq:abelSplit} we have $eL_*(t)=s_*(t)-p(t)>0$.
\end{proof}

\subsection{Splitting the integral and estimating the first two terms}
For $R<b\leqslant2\pi$ the sign of the integral~\eqref{abel} is already known by Lemma~\ref{lem:abelSign}.
What changes as $b$ increases further?
The function $s_*$ remains positive, while $p$ by~\eqref{Xshift} has period $2\pi$.
On each segment of length $2\pi$ the function $p$ takes values of both signs.
Thus on $[\pi,b]$ we estimate the integrals of $s_*$ and $p$ separately.
For the first a real change of variable suffices.
In the second we shift the integration from the segment to two vertical rays.

\smallskip
For $b\geqslant2\pi$ set
\begin{equation}\label{eq:abelKernel}
 h_0\coloneqq\pi+R,
 \qquad
 d\coloneqq b-\pi,
 \qquad
 k(t)\coloneqq\frac{b+R}{(t+R)\sqrt{b-t}},
 \quad
 R\leqslant t<b.
\end{equation}
Retain the difference $s_*-p$ on $[R,\pi]$ where we know its sign.
On the rest of the interval separate the terms in~\eqref{eq:abelSplit}.
Then from~\eqref{abel} and~\eqref{eq:abelKernel} we obtain
\begin{equation}\label{three}
 e(b+R)B(b)
 =
 \int\limits_R^\pi(s_*-p)k+\int\limits_\pi^b s_*k-\int\limits_\pi^b pk.
\end{equation}

The first two integrals in~\eqref{three} are positive.
To prove that $B(b)>0$ it suffices to bound them from below and the third integral from above.
It is essential here that we subtract the third integral.
When shifting to the vertical rays we retain the sign of the contribution of one of them.

For the numerical estimates below we need only the inequalities
\[
 3{,}1415<\pi<3{,}1416,
 \qquad
 2{,}7182<e<2{,}7183,
 \qquad
 1{,}4142<\sqrt2<1{,}4143.
\]

\smallskip
We start with an estimate useful on both segments.
How can we estimate $\sin\xi(t)$ without finding $\xi(t)$?
We use the equation for the second inverse function.

\begin{Lemma}\label{lem:lowerSine}
For $t\geqslant R$ we have the inequality
\begin{equation}\label{eq:lowerSine}
 s_*(t)\geqslant\frac{2t}{t^2-1}.
\end{equation}
\end{Lemma}
\begin{proof}
Fix $t\geqslant R$ and set $\xi\coloneqq\xi(t)$.
From~\eqref{eq:modelPhi} for this value of $t$ it follows that $t=\xi+\cot\frac\xi2$.
Thus
\[
 \frac2{\sin\xi}=\cot\frac\xi2+\tan\frac\xi2=t-\left(\xi-\tan\frac\xi2\right).
\]
How can we bound the subtrahend from below?
Multiplying it by $t$, we obtain
\[
 t\left(\xi-\tan\frac\xi2\right)
 =
 \left(\xi+\cot\frac\xi2\right)\left(\xi-\tan\frac\xi2\right)
 =
 \xi^2+2\xi\cot\xi-1.
\]
Since $0<\xi\leqslant\frac\pi2$, we have $\xi\cot\xi\geqslant\cos\xi\geqslant1-\frac{\xi^2}2$.
Hence the product is at least one.
Thus $\frac2{\sin\xi}\leqslant t-\frac1t$, which gives~\eqref{eq:lowerSine}.
\end{proof}

\begin{Lemma}\label{lem:abelFirst}
For $b\geqslant2\pi$ we have the inequality
\begin{equation}\label{eq:firstPositive}
 \int\limits_R^\pi(s_*-p)k
 \geqslant
 \frac2{\sqrt{h_0}}\left(\ln\frac{2(\pi^2-1)}{R^2-1}-1\right)>0{,}126.
\end{equation}
\end{Lemma}
\begin{proof}
Fix $b\geqslant2\pi$.
By~\eqref{eq:abelKernel} for $R\leqslant t\leqslant\pi$
\[
 k(t)=\frac{\sqrt{b-t}}{t+R}+\frac1{\sqrt{b-t}}
 \geqslant
 \frac2{\sqrt{t+R}}\geqslant\frac2{\sqrt{h_0}}.
\]
By Lemma~\ref{lem:abelSign} and~\eqref{eq:abelSplit} we have $s_*-p\geqslant0$ here.
Thus it suffices to bound the integral of the difference from below without the factor $k$.

By~\eqref{eq:lowerSine} we obtain
\[
 \int\limits_R^\pi s_*(t)\,dt\geqslant
 \int\limits_R^\pi\frac{2t}{t^2-1}\,dt=\ln\frac{\pi^2-1}{R^2-1}.
\]
On the segment $[R,\pi]$ the function $u=X(t)$ is real and increases from $\frac\pi2$ to $\pi$.
Hence substituting $t=\Phi_*(u)$ and using~\eqref{eq:modelPhi}, we find
\[
 \int\limits_R^\pi p(t)\,dt
 =
 \int\limits_{\frac\pi2}^\pi\frac{\sin u\cos u}{\cos u-1}\,du
 =
 \bigl[-\cos u-\ln(1-\cos u)\bigr]_{\frac\pi2}^\pi=1-\ln2.
\]
Subtracting and multiplying by $\frac2{\sqrt{h_0}}$ gives~\eqref{eq:firstPositive}.
\end{proof}

\begin{Lemma}\label{lem:abelSecond}
For $b\geqslant2\pi$ we have the inequality
\begin{equation}\label{eq:secondPositive}
 \int\limits_\pi^b s_*k\geqslant4\sqrt{\frac1\pi-\frac1b}.
\end{equation}
\end{Lemma}
\begin{proof}
Fix $b\geqslant2\pi$.
For $t\in[\pi,b)$ relation~\eqref{eq:lowerSine} implies $s_*(t)\geqslant\frac2t$.
Since $\sqrt t+\frac R{\sqrt t}$ increases for $t\geqslant R$, we have
\[
 \frac{b+R}{t+R}\geqslant\sqrt{\frac bt}.
\]
Substituting the estimates $s_*(t)\geqslant\frac2t$ and $\frac{b+R}{t+R}\geqslant\sqrt{\frac bt}$ into the integral
and using~\eqref{eq:abelKernel}, we obtain
\[
 \int\limits_\pi^b s_*k
 \geqslant
 \int\limits_\pi^b\frac{2\sqrt b\,dt}{t\sqrt{t(b-t)}}
 =
 \left[-4\sqrt{\frac1t-\frac1b}\right]_\pi^b
 =
 4\sqrt{\frac1\pi-\frac1b}.
\]
\end{proof}

\subsection{Estimates on the vertical rays}
In~\eqref{three} there remains the integral of $pk$.
On the real axis we have to deal with all the changes of sign of $p$ on $[\pi,b]$.
We shift the integration to the rays extending upward from the endpoints of this segment.
Then in place of the values of $p$ inside the segment we need estimates of one holomorphic function
on two rays.
For this we use Mira's construction
from~\cite[\S\,A.2, formula~(33)]{Mira}.
Instead of finding the maximum modulus on each circle we need only Schwarz's lemma
and the Schwarz--Pick inequality.

To estimate the last integral in~\eqref{three} introduce the following function holomorphic in $\HH$
\begin{equation}\label{eq:rayFunction}
 G_*(q)\coloneqq\sin X(q)-ie\cos q-i.
\end{equation}
Its real part on the line equals $p$.

For $\eta\in\overline\Delta$ set $g_*(\eta)\coloneqq1-eA(\eta)$.
Substituting~\eqref{trace} into the definition of $g_*$, for real $q$ we obtain
\begin{equation}\label{eq:diskRay}
 g_*(e^{iq})=1+i\sin X(q)+e\cos q=iG_*(q).
\end{equation}
For $q\in\HH$ the equality~\eqref{eq:diskRay} follows from the same substitution
in~\eqref{eq:functionA} by virtue of the equality $P(e^{iq})=e^{iX(q)}$.
By Assertion~\ref{st:mean} we obtain $g_*(0)\coloneqq1-eA(0)=0$.

Why do we subtract precisely these two terms in~\eqref{eq:rayFunction}, namely $ie\cos q$ and $i$?
They leave the real part on the line unchanged.
Moreover, since $g_*(0)=0$, we obtain
$G_*(t+iy)=O(e^{-y})$ as $y\to+\infty$ uniformly in $t$.
This will allow us to close the contour in the upper half-plane.

Under the mapping $\eta=e^{iq}$ both rays become radii of the disk.
In particular, for $q=\pi+iy$ we obtain $\eta=-e^{-y}$.
Thus on the left ray in~\eqref{eq:diskRay} we need the values of $g_*$ on the negative real axis.
On the right ray, in contrast, we need a bound on the modulus in the disk.

\begin{Lemma}\label{lem:abelMajor}
Let $|\eta|=r\leqslant1$ and
$\varphi(r)\coloneqq\frac{e^{-1}+r}{1+e^{-1}r}$.
Then
\begin{equation}\label{eq:radialIntegral}
 g_*(\eta)=\frac{e\eta}2+\int\limits_0^1 P(t\eta)\,dt,
 \qquad
 |P(\eta)|\leqslant r\varphi(r),
 \qquad
 -g_*(-r)\geqslant r\cosh1.
\end{equation}
\end{Lemma}
\begin{proof}
Fix $\eta\in\Delta$.
By~\eqref{eq:meanProduct}
\[
 (\eta g_*(\eta))'=1-e(\eta A(\eta))'=e\eta+P(\eta).
\]
Integrating from zero to $\eta$ along the radius and dividing by $\eta\ne0$, we obtain
the first equality in~\eqref{eq:radialIntegral}.
For $\eta=0$ both sides of the first equality in~\eqref{eq:radialIntegral} vanish.

By Lemma~\ref{lem:inverseDisk} the function $P$ maps the disk into itself and $P(0)=0$.
By Schwarz's lemma the function $\frac{P(\eta)}\eta$ after removal of the singularity at zero
maps the disk into itself since its value at zero is $e^{-1}<1$.
By the Schwarz--Pick inequality its value at $\eta$ has the form
\[
 \frac{e^{-1}+w}{1+e^{-1}w},
 \qquad
 |w|\leqslant r.
\]
The squared modulus of this fraction on the circle $|w|=r$ increases with $\re w$.
Hence the modulus does not exceed $\varphi(r)$.

For $0<r<1$ the function $P$ is real at $-r$ by Lemma~\ref{lem:inverseDisk}.
It follows from~\eqref{implicit} that $P(-r)<0$ and
\[
 -P(-r)=r\exp\left(-\frac{1+P(-r)}{1-P(-r)}\right)\geqslant\frac re.
\]
By the first equality in~\eqref{eq:radialIntegral} we obtain
\[
 -g_*(-r)\geqslant\frac{er}2+\int\limits_0^1\frac{tr}e\,dt=r\cosh1.
\]
We pass to the circle by continuity.
\end{proof}

\subsection{Shifting the integral to the vertical rays}

Extend $k$ by~\eqref{eq:abelKernel} to the upper half-plane.
Choose the branch of the square root positive to the left of $b$.
Set
\begin{equation}\label{eq:rightRay}
 Q_b\coloneqq-\re\int\limits_0^\infty g_*(e^{ib-y})k(b+iy)\,dy.
\end{equation}
The minus sign is due to the orientation of the boundary of the rectangle.

\begin{center}
\begin{tikzpicture}[x=1.25cm,y=.95cm,>=stealth,font=\small]
 \draw[->] (-.65,0)--(6.6,0) node[right] {$\re q$};
 \draw[thick,blue!65!black] (0,0)--(5.65,0) arc(180:90:.35)--(6,1.9)--(0,1.9)--cycle;
 \draw[thick,->,blue!65!black] (2.5,0)--(3.2,0);
 \draw[thick,->,blue!65!black] (6,.8)--(6,1.4);
 \draw[thick,->,blue!65!black] (3.2,1.9)--(2.5,1.9);
 \draw[thick,->,blue!65!black] (0,1.4)--(0,.8);
 \draw[dashed] (0,1.9)--(0,2.4) (6,1.9)--(6,2.4);
 \node[below] at (0,0) {$\pi$};
 \draw[fill=white] (6,0) circle (1.7pt) node[below] {$b$};
 \node[above right] at (0,1.9) {$\pi+iY$};
 \node[above left] at (6,1.9) {$b+iY$};
\end{tikzpicture}\par\nopagebreak
{\small We traverse the right side upward and the left side downward.
A quarter-disk has been removed at $b$.}
\end{center}

\begin{Lemma}\label{lem:rectangle}
For $b\geqslant2\pi$ we have the identity
\begin{equation}\label{rectangle}
 \int\limits_\pi^b pk=Q_b+
 \int\limits_0^\infty g_*(-e^{-y})\re k(\pi+iy)\,dy.
\end{equation}
\end{Lemma}
\begin{proof}
Fix $b\geqslant2\pi$.
Integrate $G_*k$ counterclockwise along the boundary of the rectangle with vertices
$\pi$, $b$, $b+iY$, $\pi+iY$, removing a quarter-disk of radius $\varepsilon$ centered at $b$.
The pole $-R$ lies outside the rectangle.
We can pass to the bottom side by continuity away from $b$.
At $b$ the detour contributes $O(\sqrt\varepsilon)$ since near $b$ the function $G_*$
is bounded and on the arc $k=O\left(\varepsilon^{-\frac12}\right)$.
The contribution of the top side tends to zero as $Y\to+\infty$ by the uniform estimate
$G_*(t+iY)=O(e^{-Y})$.
The same estimates give absolute convergence of the integrals on the rays.

By Cauchy's theorem, passing to the limit first as $\varepsilon\to0+$
and then as $Y\to+\infty$, we obtain
\[
 \int\limits_\pi^b pk=\re\int\limits_0^\infty
 [iG_*(\pi+iy)k(\pi+iy)-iG_*(b+iy)k(b+iy)]\,dy.
\]
Substitute~\eqref{eq:diskRay}.
Since $g_*(-e^{-y})$ is real, by~\eqref{eq:rightRay} we obtain~\eqref{rectangle}.
\end{proof}

\subsection{Estimate on the right ray}

How can we improve the modulus estimate?
Substitute $\eta=e^{ib-y}$ into~\eqref{eq:radialIntegral}.
The argument of the first term equals $b$ modulo $2\pi$.
Thus at the start of the second period it helps to take the argument of the kernel into account too.

\begin{Lemma}\label{lem:rightRay}
For $b\geqslant2\pi$ we have the bound $Q_b<3{,}044$.
If $2\pi\leqslant b\leqslant\frac{5\pi}2$, then $Q_b<2{,}60$.
\end{Lemma}
\begin{proof}
Fix $b\geqslant2\pi$.
From~\eqref{eq:abelKernel} for $y>0$ we obtain
\begin{equation}\label{eq:rayArgument}
 |k(b+iy)|\leqslant\frac1{\sqrt y},
 \qquad
 \arg k(b+iy)=\frac\pi4-\arctan\frac y{b+R}.
\end{equation}
Set $r\coloneqq e^{-y}$.
By~\eqref{eq:rightRay}, \eqref{eq:radialIntegral} and~\eqref{eq:rayArgument}
\[
 Q_b\leqslant\frac{e\sqrt\pi}2+
 \int\limits_0^\infty\int\limits_0^1 tr\varphi(tr)\,\frac{dt\,dy}{\sqrt y}.
\]
Here we used the equality
$\int\limits_0^\infty e^{-cy}\frac{dy}{\sqrt y}=\sqrt{\frac\pi c}$ for $c>0$.
Thus the integral of $tr$ with the same factor $\frac1{\sqrt y}$ equals $\frac{\sqrt\pi}2$,
and that of $(tr)^2$ equals $\frac13\sqrt{\frac\pi2}$.
The ratio of the second integral to the first equals $\frac{\sqrt2}3$.
Since the linear fractional function $\varphi$ in Lemma~\ref{lem:abelMajor} is concave,
Jensen's inequality gives
\[
 Q_b\leqslant\frac{\sqrt\pi}2
 \left(e+\varphi\left(\frac{\sqrt2}3\right)\right)<3{,}044.
\]

Now let $2\pi\leqslant b\leqslant\frac{5\pi}2$.
By~\eqref{eq:rayArgument} the angle $b-2\pi+\arg k(b+iy)$ lies between $-\frac\pi4$ and $\frac{3\pi}4$.
In the first term of~\eqref{eq:radialIntegral} use the estimate
$\cos(b-2\pi+\arg k(b+iy))\geqslant-\frac1{\sqrt2}$,
and under the integral use $|P(t\eta)|\leqslant tr$. We obtain
\[
 Q_b\leqslant\frac{\sqrt\pi}2\left(\frac e{\sqrt2}+1\right)<2{,}60.
\]
\end{proof}

\subsection{Estimate on the left ray}

The second integral in~\eqref{rectangle} reduces the upper bound just obtained.
Let us determine by how much.
Recall that $h_0\coloneqq\pi+R$, $d\coloneqq b-\pi$.

\begin{Lemma}\label{lem:leftRay}
For $b\geqslant2\pi$ we have the inequality
\begin{equation}\label{eq:leftRay}
 \int\limits_0^\infty g_*(-e^{-y})\re k(\pi+iy)\,dy
 \leqslant
 -\frac{2\cosh1}{\sqrt{h_0}}\left(1-\frac2{h_0^2}-\frac1{2d^2}\right).
\end{equation}
\end{Lemma}
\begin{proof}
Fix $b\geqslant2\pi$.
For $y>0$ set $u\coloneqq\frac y{h_0}$, $v\coloneqq\frac yd$.
Since $h_0<2\pi\leqslant2d$, we have $v\leqslant2u$.
Concavity of the arctangent on the positive half-axis gives
\[
 0\leqslant-\arg k(\pi+iy)=\arctan u-\frac12\arctan v\leqslant\arctan u.
\]
Hence $\re k(\pi+iy)>0$ and by~\eqref{eq:abelKernel}
\[
 \frac{\re k(\pi+iy)}{k(\pi)}
 \geqslant
 \frac1{(1+u^2)(1+v^2)^{\frac14}}
 \geqslant
 1-u^2-\frac{v^2}4.
\]
For the last step use the tangent at zero as a lower bound for each reciprocal factor
as a function of $u^2$ and $v^2$, respectively.
Use
$1-AB\leqslant(1-A)+(1-B)$ for $0<A,B\leqslant1$.

The last inequality in~\eqref{eq:radialIntegral} implies $g_*(-e^{-y})\leqslant-e^{-y}\cosh1$.
Multiply both sides by $\re k(\pi+iy)>0$ and on the right substitute
$\re k(\pi+iy)\geqslant k(\pi)\left(1-u^2-\frac{v^2}4\right)$. We obtain
\[
 \int\limits_0^\infty g_*(-e^{-y})\re k(\pi+iy)\,dy
 \leqslant
 -k(\pi)\cosh1\int\limits_0^\infty e^{-y}
 \left(1-\frac{y^2}{h_0^2}-\frac{y^2}{4d^2}\right)dy.
\]
The integral on the right equals
$1-\frac2{h_0^2}-\frac1{2d^2}>0$ since integrating by parts twice gives
$\int\limits_0^\infty y^2e^{-y}\,dy=2$.
Substituting $k(\pi)\geqslant\frac2{\sqrt{h_0}}$ gives~\eqref{eq:leftRay}.
\end{proof}

\begin{Corollary}\label{cor:abelThird}
For the third integral in~\eqref{three} we have the estimates
\begin{equation}\label{eq:thirdUpper}
 \int\limits_\pi^b pk<
 \begin{cases}
  2{,}60-1{,}14,&2\pi\leqslant b\leqslant\frac{5\pi}2,\\
  3{,}044-1{,}182,&b\geqslant\frac{5\pi}2.
 \end{cases}
\end{equation}
Both estimates apply at the common endpoint.
\end{Corollary}
\begin{proof}
Fix $b\geqslant2\pi$.
For $d\geqslant\pi$ the right-hand side of~\eqref{eq:leftRay} is less than $-1{,}14$,
and for $d\geqslant\frac{3\pi}2$ it is less than $-1{,}182$.
It remains to substitute these bounds and the estimates of Lemma~\eqref{rectangle} into~\ref{lem:rightRay}.
\end{proof}

\begin{Assertion}\label{st:abel}
For each $b>R$ we have $B(b)>0$.
For $b\geqslant2\pi$ we have the bound $e(b+R)B(b)>0{,}012$.
\end{Assertion}
\begin{proof}
Fix $b>R$.
For $b\leqslant2\pi$ it suffices to use Lemma~\ref{lem:abelSign} and the definition~\eqref{abel}.

Let $b\geqslant2\pi$.
Substitute into~\eqref{three} the estimates~\eqref{eq:firstPositive}, \eqref{eq:secondPositive}
and~\eqref{eq:thirdUpper}.
If $b\leqslant\frac{5\pi}2$, then
\[
 e(b+R)B(b)>\frac4{\sqrt{2\pi}}+1{,}14-2{,}60>0{,}13.
\]
If $b\geqslant\frac{5\pi}2$, then
\[
 e(b+R)B(b)>0{,}126+4\sqrt{\frac3{5\pi}}+1{,}182-3{,}044>0{,}012.
\]
\end{proof}

\section{Comparison on an arbitrary interval}

We already know that equality holds on the comparison intervals.
It remains to determine whether it can hold at even one point of any other interval.
We begin by applying our estimate of the Abel integral.

\subsection{Applying positivity of the Abel integral}
We show how to use positivity of the Abel integral to estimate the integral in~\eqref{divided}.
In the proof of Lemma~10 after formula~(26) Mira takes the factor
$\frac{t+4}{(t-x)\sqrt{t-l}}$ (see~\cite[\S\,6.2]{Mira}).
Here it is more convenient to determine which property ensures the desired sign when we replace $t+4$ by $t+R$.

If $L_*$ were nonnegative to the right of $R$, we could multiply it
by any positive function while preserving the sign of the integral.
However, we know only the sign of the integral~\eqref{abel} for all upper limits.
First let us see what happens if we stop integration earlier while keeping the denominator unchanged.

\begin{Lemma}\label{lem:partialAbel}
Let $b>R$, suppose $p_*$ is continuous on $[R,b]$ and
\begin{equation}\label{eq:positiveAbel}
 B_*(u)\coloneqq\int\limits_R^u\frac{p_*(t)}{\sqrt{u-t}}\,dt\geqslant0,
 \qquad
 R<u\leqslant b.
\end{equation}
Then for each $d\in[R,b]$ we have the inequality
\begin{equation}\label{eq:partialAbel}
 \int\limits_R^d\frac{p_*(t)}{\sqrt{b-t}}\,dt\geqslant0.
\end{equation}
\end{Lemma}
\begin{proof}
Fix $R<d<b$.
Consider the product of two Abel kernels on the triangle $R<t<u<d$.
Which factor will yield, after integration with respect to $u$, the quantity $\frac1{\sqrt{b-t}}$?
The substitution $u=t+(d-t)\sin^2\theta$ eliminates the product of square roots.
Introduce the factor $\frac1{b-u}$ and set $x\coloneqq\tan\theta$.
Then
\[
 \int\limits_t^d\frac{du}{(b-u)\sqrt{(u-t)(d-u)}}
 =
 2\int\limits_0^\infty\frac{dx}{b-t+(b-d)x^2}
 =
 \frac\pi{\sqrt{(b-t)(b-d)}}.
\]
Multiply both sides by $p_*(t)$ and integrate from $R$ to $d$.
We may interchange the order of integration by Fubini's theorem
since the same computation with $|p_*|$ gives a finite integral.
We obtain
\[
 \int\limits_R^d\frac{p_*(t)}{\sqrt{b-t}}\,dt
 =
 \frac{\sqrt{b-d}}\pi
 \int\limits_R^d\frac{B_*(u)}{(b-u)\sqrt{d-u}}\,du\geqslant0.
\]
For $d=R$ the integral in~\eqref{eq:partialAbel} vanishes and for $d=b$ it equals $B_*(b)$.
\end{proof}

\smallskip
Now consider a nonnegative nonincreasing function $a$.
Each horizontal line cuts the region below its graph in an initial interval.
Thus in this case it suffices to know the signs of the integrals~\eqref{eq:partialAbel}.

\begin{Lemma}\label{lem:decrease}
Suppose the hypotheses of Lemma~\ref{lem:partialAbel} hold and $a$ is nonnegative
and nonincreasing on $(R,b]$.
If the integral on the left converges absolutely, then
\begin{equation}\label{weightedAbel}
 \int\limits_R^b\frac{p_*(t)a(t)}{\sqrt{b-t}}\,dt\geqslant a(b)B_*(b).
\end{equation}
\end{Lemma}
\begin{proof}
Fix the functions $p_*$ and $a$.
Subtract from $a(t)$ its minimum value $a(b)$.
For each $y>0$ the set of points $t$ where $a(t)-a(b)>y$ is either empty
or an initial interval with left endpoint $R$.
By Lemma~\ref{lem:partialAbel} the integral of $\frac{p_*(t)}{\sqrt{b-t}}$
over this set is nonnegative.
Integrating with respect to $y$ and interchanging the order of integration, we obtain
\[
 0\leqslant
 \int\limits_R^b
 \left(\int\limits_0^{a(t)-a(b)}dy\right)\frac{p_*(t)}{\sqrt{b-t}}\,dt
 =
 \int\limits_R^b\frac{p_*(t)a(t)}{\sqrt{b-t}}\,dt-a(b)B_*(b).
\]
Since $0\leqslant a(t)-a(b)\leqslant a(t)$, the assumption of absolute convergence
allows us to apply Fubini's theorem.
\end{proof}

\subsection{Contribution of the part of the interval to the right of \texorpdfstring{$R$}{R}}

We return to~\eqref{divided}.
Let $I\coloneqq(l,r)$, $x\in I$, $r>R$.
If $|x|\leqslant R$, then $L_*(x)=0$.
For points to the left of $-R$ consider for now only the term with numerator $L_*(t)$.

\begin{Lemma}\label{lem:outerPart}
If $-R\leqslant x\leqslant R$ or $R-2\pi\leqslant l<x<-R$, then
\begin{equation}\label{eq:outerPart}
 \int\limits_R^r\frac{L_*(t)\,dt}{(t-x)\sqrt{(t-l)(r-t)}}>0.
\end{equation}
\end{Lemma}
\begin{proof}
Fix $l$, $r$ and $x$.
By~\eqref{factorAbel} in Lemma~\ref{lem:decrease} we should set
\[
 b\coloneqq r,
 \qquad
 p_*(t)\coloneqq\frac{L_*(t)}{t+R},
 \qquad
 a(t)\coloneqq\frac{t+R}{(t-x)\sqrt{t-l}}.
\]
Then $B_*=B$ by~\eqref{eq:positiveAbel} and~\eqref{abel}.
By Assertion~\ref{st:abel} we have $B(u)>0$ for each $u\in(R,r]$.

For $x\geqslant-R$ the fraction $\frac{t+R}{t-x}=1+\frac{R+x}{t-x}$ is nonincreasing.
Hence the function $a$ decreases.
If $x=R$, then the singularity at $t=R$ in~\eqref{eq:outerPart} is removable
since by Lemma~\ref{lem:trace} the function $L_*$ is continuously differentiable and $L_*(R)=0$.

Let $R-2\pi\leqslant l<x<-R$.
Then
\[
 \frac{a'(t)}{a(t)}
 =
 \frac{-x-R}{(t+R)(t-x)}-\frac1{2(t-l)}.
\]
Since $-x-R<2\pi-2R=\pi-2<\frac R2$ and $\frac{t-l}{t-x}<2$ for $t>R$, we have
\[
 \frac{(-x-R)(t-l)}{(t+R)(t-x)}<\frac R{t+R}<\frac12.
\]
Thus $a$ decreases in this case too.
In both cases only an integrable inverse square root singularity remains at the right endpoint.
By~\eqref{weightedAbel} the integral in~\eqref{eq:outerPart} is at least $a(r)B(r)>0$.
\end{proof}

\subsection{When one divided difference suffices}

Translation by $2\pi j$ and reflection about zero preserve the comparison
if we transform the interval together with the point.
This follows from evenness and periodicity of $U$, $V$ and formula~\eqref{poisson}.
In particular, reflection about $\pi$ is admissible.

\begin{center}
\begin{tikzpicture}[x=1cm,y=.75cm,>=stealth,font=\small]
 \draw[->] (-.6,0)--(12,0) node[right] {$q$};
 \draw[very thick,blue!70!black] (0,0)--(5,0) (6.2,0)--(11.2,0);
 \foreach \x/\lab in {0/{-R},5/{R},6.2/{2\pi-R},11.2/{2\pi+R}}{
  \draw (\x,.1)--(\x,-.1) node[below] {$\lab$};}
 \node[above] at (2.5,0) {$I_0$};
 \node[above] at (8.7,0) {$I_1$};
 \node[above] at (5.6,0) {$G_0$};
 \draw[|-|,thick] (1,1.1)--(5.9,1.1) node[midway,above] {$I$};
 \fill (5.45,1.1) circle (1.7pt) node[above] {$x$};
 \draw[dashed] (5.45,.52)--(5.45,1.1);
 \draw[|-|,thick] (1,-1.2)--(8,-1.2) node[midway,below] {$I$};
\end{tikzpicture}\par\nopagebreak
{\small Above, the interval $I$ contains only part of $G_0$, and below it contains the entire interval $G_0$.}
\end{center}

\begin{Lemma}\label{lem:onArc}
Suppose $I$ is not a comparison interval.
Then $V(x)>\av_I U(x)$ for $x\in I$ except possibly at points of the intervals
$G_0+2\pi j$, $j\in\mathbb Z$ contained entirely in $I$.
\end{Lemma}
\begin{proof}
Fix $I=(l,r)$ and $x\in I$.
In~\eqref{divided} the terms outside the integral are nonnegative,
namely $\sigma(x)-\sigma_0(x)$ and $\av_I\sigma_0(x)$.
It suffices to examine the integral.

Suppose that after translation $-R\leqslant x\leqslant R$.
By Lemma~\ref{lem:trace} we have $L_*(x)=0$.
For $r>R$ the contribution of the right part $t>R$ is positive by Lemma~\ref{lem:outerPart}.
For $l<-R$ the contribution of the left part $t<-R$ is also positive by oddness of $L_*$
and the substitution $t\mapsto-t$.
On the remaining part $L_*(t)=0$.
If both outer parts are absent, $I$ is a proper subinterval of $I_0$.
On some segment inside $I_0$ outside $I$ the function $\sigma_0$ is positive,
so by~\eqref{poisson} we have $\av_I\sigma_0(x)>0$.

Now suppose that after translation $R<x<2\pi-R$ but $G_0$ is not contained in $I$.
If necessary reflect the interval and the point about $\pi$ so that $r\leqslant2\pi-R$.
For $t\geqslant-R$ in~\eqref{divided} the divided difference is nonnegative
and near $x$ it is positive by~\eqref{increase} and the equality $L_*=0$ on $[-R,R]$.

If $l<-R$, it remains to consider the part $t<-R$.
The term with numerator $-L_*(x)$ is positive since $L_*(x)>0$ and $t-x<0$.
In the term with numerator $L_*(t)$ replace $t$ by $-t$.
By oddness of $L_*$ we obtain the integral~\eqref{eq:outerPart} for the interval $(-r,-l)$ and the point $-x$.
Since $R-2\pi\leqslant-r<-x<-R$, the second case of Lemma~\ref{lem:outerPart} applies.
\end{proof}

\subsection{The comparison theorem}

In Proposition~7 of Mira~\cite[\S\,5, formula~(18)]{Mira} the equality condition is
that the functions coincide on the entire interval.
Zhang~\cite[\S\,1.2, Lemma~1.11, formula~(1.9a)]{Zhang} also proved the inequality itself.
To characterize equality at one point we still need to consider the intervals
contained entirely in $I$.
Here we use the inequality~\eqref{gap}.

\begin{Theorem}\label{th:comparison}
On each bounded open interval $I$ the following inequality holds
\begin{equation}\label{compare}
 V(x)\geqslant\av_I U(x),
 \qquad
 x\in I.
\end{equation}
Equality at even one point $x\in I$ holds if and only if
$I=I_j$ for some $j\in\mathbb Z$.
\end{Theorem}
\begin{proof}
Fix an interval $I$.
For $I=I_j$ equality in~\eqref{compare} follows from Corollary~\ref{cor:divided}.

Let $I$ differ from all comparison intervals.
Denote by $u$ the bounded harmonic extension of $U$ from the slits to $\Omega_I$.
Outside $I$ on the line $u=U\leqslant V$.
If in $I$ we have $u\geqslant V$ at some point, then the maximum $M$
of the difference $u-V$ on the line is nonnegative and is attained at some point $x\in I$.
Indeed, it suffices to consider the maximum on the closure of $I$,
and if this maximum is zero take the indicated interior point.

By Lemma~\ref{lem:onArc} after translation we may assume that $x\in G_0$ and $G_0\subset I$.
Hence $\Omega_{G_0}\subset\Omega_I$.
The function $u$ is already harmonic in $\Omega_{G_0}$ and continuous up to the slits.
By uniqueness of the solution of the Dirichlet problem, $u(x)=\av_{G_0}u(x)$.
By positivity of the kernel in~\eqref{poisson} and the inequality~\eqref{gap} we obtain
\[
 u(x)=\av_{G_0}u(x)\leqslant\av_{G_0}V(x)+M<V(x)+M.
\]
This contradicts the choice of $x$.
\end{proof}

\section{The coefficient bound and recovery of the function}

\subsection{The coefficient bound and arc images in the case of equality}
In the proof of Theorem~1 Mira shows that the arc images coincide with the comparison intervals
for the chosen extremal (see~\cite[\S\,7]{Mira}).
We give the argument under more general hypotheses without assuming extremality of $f$.
The coefficient inequality follows directly from~\eqref{key}.
We also retain the equality condition since without it we cannot yet apply
Theorem~\ref{th:Stupin:uniqunessOfExtremalFunctionInB}.

\begin{Assertion}\label{st:estimate}
Let $f$ have the form~\eqref{eq:rotatedAtoms} and suppose $\Phi_n'$ has in each period $T$ exactly $2m$
real zeros counted with multiplicity.
Then $\re\{f\}_n\leqslant\frac2e$.
If $\re\{f\}_n=\frac2e$, then the arc images for $\Phi_n$ are precisely the family of
intervals $I_j$, $j\in\mathbb Z$.
\end{Assertion}

\begin{proof}
Let $f$ satisfy the hypotheses of the assertion.
Consider on the real axis the function $L\coloneqq V-\mathcal PU$.
By Lemma~\ref{lem:operator} the function $L$ is continuous with period $T$.
By Theorem~\ref{th:comparison} on each arc image $L\geqslant0$.
Outside the arc images $L=\sigma\geqslant0$.

In the equality~\eqref{key} obtained from Lemma~\ref{lem:twomeans} and Assertion~\ref{st:balance}
take $W\coloneqq U$.
By~\eqref{eq:choiceV} and~\eqref{average} on a segment $J$ of length $T$ we obtain
\begin{equation}\label{eq:integralL}
 0\leqslant\int\limits_J L(\chi(x))\,dx=\frac Te-\frac T2\re\{f\}_n.
\end{equation}
Hence $\re\{f\}_n\leqslant\frac2e$.

If $\re\{f\}_n=\frac2e$, then by~\eqref{eq:integralL} the integral of the continuous nonnegative function $L\circ\chi$
vanishes.
Thus $L\circ\chi=0$ on $J$.
By Lemma~\ref{lem:boundary} the segment $\chi(J)$ has length $T$.
By periodicity $L$ vanishes on the whole line.

In each arc image $I$ choose an interior point $q$.
At this point $V(q)=\av_I U(q)$.
By Theorem~\ref{th:comparison} each such interval coincides with one of the intervals $I_j$.
If any of these intervals were missing, its center $2\pi j$
would lie outside all arc images since $R<\pi$.
Then $L(2\pi j)=\sigma(2\pi j)>0$, which is impossible.
\end{proof}

\subsection{Recovering the function from the arc images}
Coincidence of the arc images does not yet imply coincidence of the arcs themselves.
In~\cite[\S\,7]{Mira} the next step is to prove equality of the imaginary parts of the inverse functions
using the maximum principle and then to compute the residues.

We show how to find $t(f)$ without determining each $\alpha_j$ separately.
By Assertion~\ref{st:estimate} in the equality case $f$ and $F(-z^n,1)$ have the same slits in the Dirichlet problem.
Hence in~\eqref{balance} both functions have the same operator $\mathcal P$.
What can this fact alone tell us about the two functions?

\smallskip
Consider two functions of the form~\eqref{map} with the same $n$ satisfying the hypotheses of
Lemma~\ref{lem:betweenPoles}.
We do not prescribe the number of terms in advance.
We use a tilde for the second function and the corresponding quantities.

\begin{Lemma}\label{lem:sameAverages}
If the families of arc images coincide, then for every continuous real $T$-periodic function $W$
we have
\begin{equation}\label{eq:sameAverages}
 \int\limits_0^T W(\chi(x))\,dx=\int\limits_0^T W(\widetilde\chi(x))\,dx.
\end{equation}
\end{Lemma}
\begin{proof}
Fix two such functions $\Phi_n$ and $\widetilde\Phi_n$.
Denote the difference between the left and right sides of~\eqref{eq:sameAverages} by $\mathcal D(W)$.
Subtracting the identities~\eqref{balance} for $\Phi_n$ and $\widetilde\Phi_n$ term by term
and using the coincidence of the operators $\mathcal P$, we obtain
\[
 2\mathcal D(W)=\mathcal D(\mathcal PW).
\]
How can this equality hold for all $W$?
If $\|W\|_\infty\leqslant1$, then $|\mathcal D(W)|\leqslant2T$.
By Lemma~\ref{lem:operator} we also have $\|\mathcal PW\|_\infty\leqslant1$.
Thus the supremum of $|\mathcal D(W)|$ over the unit ball
does not exceed half of itself.
Hence it vanishes and by linearity $\mathcal D(W)=0$ for all $W$.
\end{proof}

\smallskip
To recover the variable $q=\chi(x)$ it suffices to find one interval
on which both inverses are smooth.
This is where we need the portion of the line left between the arc images.

\begin{Lemma}\label{lem:oneGap}
Suppose the arc images coincide and their union misses a nonempty open interval.
Then $\Phi_n=\widetilde\Phi_n$ and the sums of the parameters of both functions are equal.
\end{Lemma}
\begin{proof}
Choose an open interval $G$ of length less than $T$ inside this gap.
By Lemmas~\ref{lem:graph} and~\ref{lem:boundary} on the preimage of $G$ under $\chi$
we have the equality $\chi=\Phi_n$ and the inequality $\Phi_n'>0$.
The same holds for the second function.

Take an arbitrary continuous real function $W$ with compact support in $G$.
Extend it by zero to a segment of length $T$ containing $G$ and then extend it periodically.
In each integral in~\eqref{eq:sameAverages} choose as the interval of integration
the preimage of this segment under the corresponding map.
By Lemma~\ref{lem:boundary} both preimages have length $T$.
Changing variables on the preimages of $G$, we obtain
\[
 \int\limits_G W(q)
 \left((\chi^{-1})'(q)-(\widetilde\chi^{-1})'(q)\right)dq=0.
\]
Since $W$ is arbitrary, the continuous difference of the derivatives vanishes on $G$.
Thus $\chi^{-1}(q)=\widetilde\chi^{-1}(q)+c$ on $G$ for some $c\in\R$.

Setting $u\coloneqq\widetilde\chi^{-1}(q)$, we obtain $\Phi_n(u+c)=\widetilde\Phi_n(u)$
on an open interval and by the identity theorem for meromorphic functions on the entire plane.
Subtract $u$ and set $u=iy$.
As $y\to+\infty$ each cotangent in~\eqref{map} tends to $-i$.
Denoting the sums of the parameters by $t$ and $\widetilde t$, we obtain $c-it=-i\widetilde t$.
Hence $c=0$ and $t=\widetilde t$.
\end{proof}

\begin{Assertion}\label{st:recover}
Under the hypotheses of Assertion~\ref{st:estimate} the equality $\re\{f\}_n=\frac2e$
implies that $t(f)=1$ and $\Phi_n=\Phi_*$.
\end{Assertion}
\begin{proof}
Fix a function $f$ satisfying the hypotheses of the assertion.
By Assertion~\ref{st:estimate} the arc images for $\Phi_n$ are precisely the intervals $I_j$.
The function $\Phi_*$ in~\eqref{eq:modelPhi} has the same arc images.
Since $R<\pi$, between $I_0$ and $I_1$ there remains a nonempty gap $(R,2\pi-R)$.
By Lemma~\ref{lem:oneGap} the functions $\Phi_n$ and $\Phi_*$ coincide and the sums of the parameters are equal.
By~\eqref{eq:rootsAverage} for the function $F(-z^n,1)$ the sum of the parameters is one.
Hence $t(f)=1$.
\end{proof}

\section{Proof of the Krzyz conjecture}
\label{sec:krzyzProof}
At the beginning of the paper we saw that to apply
Theorem~\ref{th:Stupin:uniqunessOfExtremalFunctionInB}
it does not suffice to find $m_n$, that is, the maximum of $|\{f\}_n|$ in the class $B$.
We can now establish the missing equality $\{f\}_n=2\{f\}_0$ for each normalized
global extremal.

\smallskip
The coefficient bound and all equality cases for $0<|f(z)|\leqslant1$ are given by Theorem~1 of Mira
(see~\cite[\S\,1]{Mira}).
Under the condition $0<|f(z)|<1$ Zhang obtained the same result
(see~\cite[\S\,1.1, proof of Conjecture~1.1]{Zhang}).
By the maximum modulus principle passing to the class $B$ adds only constants of modulus one.
In the theorem of Mira and Zhang (Theorem~\ref{th:Krzyz}) the equality $|f(0)|=\frac1e$
follows directly from the form of the extremals.

In our proof we first find the modulus of the constant term and only then determine the form of the extremals.

\begin{Theorem}[Mira, Zhang]\label{th:Krzyz}
For each positive integer $n\geqslant1$ and every function $f\in B$ we have the inequality
\[
 |\{f\}_n|\leqslant\frac2e.
\]
Equality holds precisely for functions of the form $e^{i\theta}F(-e^{i\varphi}z^n,1)$,
where $\theta,\varphi\in\R$.
For every global extremal $|f(0)|=\frac1e$.
\end{Theorem}
\begin{proof}
Fix $n\in\mathbb N$.
By Theorem~\ref{th:extremalChoice} there exists a global extremal $g$ with the largest parameter $t$
for which $g(0)>0$, $\{g\}_n=m_n$ and all zeros of $Q$ lie on the circle.
Fix such a function $g$.
By Lemma~\ref{lem:rotated} the corresponding derivative $\Phi_n'$ has in each period $T$ exactly $2m$
real zeros counted with multiplicity.
By Assertion~\ref{st:estimate} we obtain $m_n\leqslant\frac2e$.
On the other hand, $\{F(-z^n,1)\}_n=\frac2e$.
Hence $m_n=\frac2e$.

Since $\{g\}_n=\frac2e$, by Assertion~\ref{st:recover} the parameter satisfies $t(g)=1$.
It is here that the choice of an extremal with the largest parameter is essential.
For any global extremal $f$ we now have $t(f)\leqslant t(g)=1$.
Returning to the definition of the parameter $t$, we obtain
\[
 |f(0)|=e^{-t(f)}\geqslant e^{-t(g)}=\frac1e.
\]

Let $f$ be an arbitrary global extremal.
By rotations in the planes of the variables $z$ and $w$ normalize it so that $\{f\}_0>0$ and $\{f\}_n>0$.
This preserves $t(f)$.
On $B_+$ the function $f$ also maximizes the functional $u\mapsto|\{u\}_n|$.
Thus it is locally extremal in the topology $\tau_{B_+}$.
By Corollary~\ref{cor:Stupin:B_t_extremal_Th} the function $f$ belongs to $\mathfrak B(n)$.
Hence $f\in\mathfrak E(n)$.
By Theorem~\ref{th:Stupin:f_n_ge_2f_0} we have $\{f\}_n\geqslant2\{f\}_0$.
Substituting $\{f\}_n=m_n=\frac2e$ and $\{f\}_0=|f(0)|\geqslant\frac1e$ into~\eqref{eq:Stupin:f_n_ge_2f_0}, we obtain
\[
 \frac2e=\{f\}_n\geqslant2\{f\}_0\geqslant\frac2e.
\]
Thus $\{f\}_0=\frac1e$ and $\{f\}_n=2\{f\}_0$.

By Theorem~\ref{th:Stupin:localExtremalIsExtremalType} $f$ belongs to $\mathbb E(n)$.
By Theorem~\ref{th:Stupin:uniqunessOfExtremalFunctionInB} we have $f(z)=F(-z^n,1)$.

Undoing both rotations, we obtain functions of the form $e^{i\theta}F(-e^{i\varphi}z^n,1)$,
where $\theta,\varphi\in\R$.

Conversely, each such function belongs to $B$.
Its coefficient of order $n$ equals $\frac2e e^{i(\theta+\varphi)}$.
The argument also applies for $n=1$.
\end{proof}

\medskip
\noindent\textbf{Conclusion.}
What remained to be established to prove the Krzyz conjecture using the results of~\cite{Stupin}?
For a normalized global extremal $f$ we already had
the inequality~\eqref{eq:Stupin:f_n_ge_2f_0} and knew that equality in it uniquely determines $f$
by two theorems~\ref{th:Stupin:localExtremalIsExtremalType}
and~\ref{th:Stupin:uniqunessOfExtremalFunctionInB}.
Even if the bound $m_n\leqslant\frac2e$ had been proved, this would only imply
$f(0)\leqslant\frac1e$.
The reverse inequality was missing.

\smallskip
What role did the choice of contour of integration play?
Applying Lemma~\ref{lem:contourCoefficient} to the contour $\gamma$ defined by~\eqref{eq:levelContour},
we expressed the real part of the coefficient of order $n$ as an integral of $\cos\chi(x)$
(equality~\eqref{moment}).
Using the two integral identities of Zhang~\cite[\S\,2.3, Lemma~2.1]{Zhang}
we obtained~\eqref{balance} for an arbitrary continuous real $T$-periodic function $W$.
Adding to~\eqref{balance} half of~\eqref{moment} gave~\eqref{key}.

For $W\coloneqq U$ and the chosen extremal the right-hand side of~\eqref{key} equals $\frac T2\left(\frac2e-m_n\right)$.
By Theorem~\ref{th:comparison} (cf. Proposition~7 of Mira,
see~\cite[\S\,5, Proposition~7, formula~(18)]{Mira}) the integrand on the left of~\eqref{key}
is nonnegative on the bases of the arcs.
Outside the bases it equals $\sigma(\chi(x))\geqslant0$.
This gave us the sharp coefficient bound.

If $m_n=\frac2e$, then for $W\coloneqq U$ the integral on the left of~\eqref{key} vanishes.
Thus the continuous nonnegative integrand vanishes identically.
Hence by Theorem~\ref{th:comparison}
each arc image coincides with one of the comparison intervals.
Positivity of $\sigma$ at the centers of these intervals allowed us to show
that all of them are arc images (Assertion~\ref{st:estimate}).

\smallskip
Why did it suffice to consider just one extremal?
By Theorem~\ref{th:extremalChoice} we could choose one with the smallest modulus of the constant term.
Once the arc images coincided, a second application of~\eqref{balance} enabled us
to recover this modulus from the derivatives of the inverse functions on a single interval
(Lemma~\ref{lem:oneGap} and Assertion~\ref{st:recover}).
It turned out to equal $\frac1e$.
Thus for each normalized global extremal $f$ we obtained the inequality $f(0)\geqslant\frac1e$.

\end{document}